\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{booktabs,lmodern,amsmath,amssymb,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,bookmarksdepth=2,pdflang={en}]{hyperref}
\newcommand{\Zp}{\mathbb Z_p}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address{Independent researcher, Colombia}
\author[V. Men{\dj}u\v{s}i\'c]{Vedran Men{\dj}u\v{s}i\'c}
\address{Independent researcher, Croatia}
\newtheorem{introtheorem}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{introcorollary}[introtheorem]{Corollary}
\newtheorem{corollary}[lemma]{Corollary}
\newtheorem{proposition}[lemma]{Proposition}
\numberwithin{equation}{section}
\newcommand{\leg}[1]{\left(\frac{#1}{p}\right)}
\newcommand{\Fp}{\mathbb F_p}
\allowdisplaybreaks[1]
\title[Third digits of binomial periods]{Reciprocal moments and third digits of binomial periods at CM parameters}
\date{December 28, 2026}
\hypersetup{pdftitle={Reciprocal moments and third digits of binomial periods at CM parameters},pdfauthor={Santiago Pineda Montoya and Vedran Mendusic}}
\begin{document}
\begin{abstract}
We study five sets of congruences of Zhi-Hong Sun by computing the first potentially nonzero digit at supersingular primes. These include an alternative argument for the central cubes evaluated by Mao and by Sun and Ye. An exact differential identity reduces the unweighted sum modulo the cube of a prime to two lower-precision moments. Rational changes of parameter reduce the calculations at discriminants $-8$ and $-12$ to two known evaluations. At $-11$ and $-19$ we compare a Cartier coefficient with a product of factorials indexed by the quadratic residues. The case of discriminant $-19$ recovers two consequences of our earlier reciprocal-weight comparison. We include the ordinary cubic comparison at discriminant $-11$ and describe how the ordinary evaluations of Sun and Ye supply the other branches. A separate application treats reciprocal weights at discriminant $-11$. We also evaluate polynomial moments at discriminants $-19$ and $-4$, using interpolation at two odd Legendre degrees in the latter case.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}
For a prime $p$, an integer $b$ prime to $p$ and $d=2,3,4,6$, define
\[
 S_d(b)=\sum_{k=0}^{p-1}\frac{g_{d,k}}{b^k},\qquad
 \begin{aligned}
 g_{2,k}&=\binom{2k}k^3,&
 g_{3,k}&=\binom{2k}k^2\binom{3k}k,\\
 g_{4,k}&=\binom{2k}k^2\binom{4k}{2k},&
 g_{6,k}&=\binom{2k}k\binom{3k}k\binom{6k}{3k}.
 \end{aligned}
\]
A base always appears in the denominator. We use the numbering in
version 7 of Sun's Debrecen paper \cite{PMD}. Its Conjectures 4.11,
4.18, 4.19, 4.22 and 4.23 ask for nine sums at split and inert primes.
On the split side the common shape of the answers is explained by the
square of a Frobenius unit root. At inert primes division by that root
is unavailable and the coefficient of $p^2$ depends on the period.

\subsection{Main results}
All congruences in the five statements are modulo $p^3$ in $\Zp$.
The symbol $\leg{a}$ denotes the Legendre symbol and
$W_p(X)=X-2p-p^2/X$ for a $p$-adic unit $X$. For odd $p$ put
\[
 e=(-1)^{(p-1)/2},\quad Q=\binom{\lfloor p/4\rfloor}{\lfloor p/8\rfloor},
 \qquad R_p=
 \begin{cases}
 p^2/(3Q^2)&p\equiv5\pmod8,\\
 -3p^2/(2Q^2)&p\equiv7\pmod8.
 \end{cases}
\]
In the split cases the displayed representations exist by the class
number one property of the corresponding quadratic orders. The
coordinates in the denominators are units by the norm equation and
the prime exclusions.

\begin{introtheorem}[Central cubes, 4.11, Mao and Sun--Ye]\label{A}
For every odd prime $p$,
\[
 e S_2(-64)\equiv
 \begin{cases} W_p(4x^2)&p=x^2+2y^2,\ p\equiv1,3\pmod8,\\
 R_p&p\equiv5,7\pmod8 .
 \end{cases}
\]
\end{introtheorem}
\begin{introtheorem}[Three bases, 4.18]\label{B}
For primes $p>7$, $p\ne71$, put $\chi=\leg{-5}$.
If $p\equiv1,3\pmod8$ and $p=x^2+2y^2$, then
\[
 S_4(256)\equiv S_4(28^4)\equiv\chi S_6(8000)\equiv W_p(4x^2).
\]
If $p\equiv5,7\pmod8$, then
\[
 S_4(256)\equiv-\frac{441}{71}S_4(28^4)
 \equiv-\frac{25}{7}\chi S_6(8000)\equiv R_p .
\]
\end{introtheorem}
The sign in Theorem~\ref{A} converts the last coefficient of
4.11 to the normalization of 4.18. Both proofs are in
Section~\ref{sec:eight}.

\begin{introtheorem}[Two bases, 4.19]\label{C}
Let $p>5$ be prime and $\psi=\leg{5}=(p/5)$. If $p\equiv1\pmod3$
and $p=x^2+3y^2$, then
\[
 S_4(-144)\equiv\psi S_6(54000)\equiv W_p(4x^2).
\]
If $p\equiv2\pmod3$, then
\[
 S_4(-144)\equiv25\psi S_6(54000)
 \equiv p^2\binom{(p-1)/2}{(p-5)/6}^{-2}.
\]
\end{introtheorem}
See Section~\ref{sec:twelve} for the proof. For $q=11,19$ write
$Q_q$ for the least positive quadratic residues modulo $q$, excluding
zero, and put $U_{q,p}=\prod_{a\in Q_q}\lfloor ap/q\rfloor !$.
The product is a unit because $a<q$.
\begin{introtheorem}[Cubic and sextic periods, 4.22]\label{D}
For primes $p\notin\{2,11,13\}$ put $\psi_{11}=\leg{-2}$.
If $(p/11)=1$ and $4p=x^2+11y^2$, then
\[
 S_3(64)\equiv \psi_{11} S_6(-32^3)\equiv W_p(x^2).
\]
If $(p/11)=-1$, then
\[
 S_3(64)\equiv\frac{160}{39}\psi_{11} S_6(-32^3)
 \equiv-\frac{25}{484}p^2 U_{11,p}^2 .
\]
\end{introtheorem}
\begin{introcorollary}[Nine inert classes, 4.23]\label{E}
For primes $p\notin\{2,3,19\}$ put $\psi_{19}=\leg{-6}$. Then
\[
 \psi_{19} S_6(-96^3)\equiv
 \begin{cases} W_p(x^2)&(p/19)=1,\ 4p=x^2+19y^2,\\
 -985p^2 U_{19,p}^2/138624 &(p/19)=-1 .
 \end{cases}
\]
\end{introcorollary}
Here $138624=384\cdot19^2$ is a unit. Sun gives two
inert classes in 4.23. Section~\ref{sec:finish} proves
Theorem~\ref{D} and Corollary~\ref{E} and recovers the printed binomials.

\subsection{Relation to earlier work}
The split evaluations except for the cubic base $64$ are theorems of
Sun and Ye \cite{SY}. We use their preprint numbering throughout.
Mao \cite[Theorem 1.2, (1.1)--(1.4)]{Mao} already proves the
inert evaluations at $-64$ and $256$, as well as the split formulas
for $p\equiv1\bmod8$ in his ranges. Together with Sun and Ye this
covers all of 4.11. Section~\ref{sec:eight} gives a different
derivation and transports the common value to $28^4$ and $8000$.
At $256$ compare also the midpoint calculation
\cite[Section 4, pp.~34--35]{Mid}.
The reciprocal product in Section~\ref{sec:identity} specializes
Sun's product congruence \cite[Theorem~2.1]{SunII}. We prove the
required form independently by an exact polynomial identity.
Sun's first and reciprocal moments \cite{SunK,SunM} fix the scale in the
two smaller discriminants. The input for central cubes is the
van Hamme congruence proved by Mortenson and refined by Z.-W. Sun
\cite{Mort,ZW}. Chan and Cooper's parameters \cite{CC}, together with
the theorems of Chisholm, Deines, Long, Nebe and Swisher \cite{CDLNS},
supply the other convergent linear series.
The comparison with a Fermat curve at nineteen in \cite{PM19}
provides the model for our calculation at eleven. We give the
comparison for both degrees, since its rational normalization and
the square needed for the final answer can be treated uniformly.

\section{Proof strategy and dependencies}
We first eliminate the reciprocal moment by a telescoping identity.
Differentiating the resulting quadratic expression in the truncated
period collapses the interior terms. Only one integration denominator
costs a digit. The resulting relation can then be used in the reverse
direction to determine the period from its moments. The arrows below
point from inputs to consequences. Dashed boxes indicate external
results and shaded boxes mark conclusions.

\begin{center}
\begin{tikzpicture}[box/.style={draw,align=center,font=\footnotesize,minimum height=11mm,text width=37mm,inner sep=3pt},
 ext/.style={box,dashed,draw=citeblue},final/.style={box,thick,fill=black!6},
 arr/.style={-{Stealth[length=2mm]}}]
\node[ext] (m) at (0,0) {Known moments\\\cite{SunK,SunM,Mort,ZW}};
\node[box] (l) at (4.8,0) {Rational pullbacks\\Lemma~\ref{pull}};
\node[ext] (d) at (9.6,0) {CM periods, comparison\\\cite{CS,Deligne,Blasius,Faltings,BO}};
\node[box] (g) at (9.6,-1.7) {Cartier calculation\\Lemma~\ref{lem:grosscartier}};
\node[box] (tr) at (0,-1.7) {Quadratic terms\\Sections~\ref{sec:eight}--\ref{sec:twelve}};
\node[ext] (k) at (4.8,-1.7) {Linear weights\\\cite{CC,CDLNS,Qi}};
\node[box] (id) at (4.8,-3.55) {Exact differential\\Proposition~\ref{prod}};
\node[box] (g2) at (9.6,-3.55) {Three moments\\Proposition~\ref{prop:grossdata}};
\node[box] (h) at (0,-3.55) {Inert evaluations\\Sections~\ref{sec:eight}--\ref{sec:twelve}};
\node[ext] (s) at (4.8,-5.45) {Ordinary inputs\\\cite{SY,Beukers}};
\node[final] (abc) at (0,-5.45) {Theorems~\ref{A}--\ref{C}};
\node[box] (o) at (9.6,-5.45) {Ordinary comparison\\Proposition~\ref{prop:grossordinary}};
\node[final] (de) at (9.6,-7.2) {Results~\ref{D}--\ref{E}\\Section~\ref{sec:finish}};
\foreach \x/\y in {m/tr,l/tr,d/g,g/g2,k/g2,k/h,tr/h,id/h,id/g2,s/abc,s/o,h/abc,o/de}
\draw[arr] (\x)--(\y);
\draw[arr] (g2.east)--++(.33,0)|-(de.east);
\end{tikzpicture}
\end{center}
The additional application in Section~\ref{sec:aims} is independent of the proofs of results~\ref{A}--\ref{E}. Lemma~\ref{lem:aimssplit} uses Proposition~\ref{prop:grossordinary}, and Lemma~\ref{lem:aimsinert} uses Proposition~\ref{prop:grossdata}. Their conclusions and Proposition~\ref{prod} give Proposition~\ref{prop:aims}.

The cubic parameter change used in Proposition~\ref{prop:grossdata}
is also proved there. The conversion to the printed factorials in
Section~\ref{sec:finish} uses Wilson's theorem. The ordinary argument
for discriminant $-11$ uses the modular polynomial before specialization.

\section{An exact differential and the third digit}\label{sec:identity}
Set $N_2=64,N_3=108,N_4=256,N_6=1728$,
$\sigma=(d-1)/d^2$, $z=N_d/b$. With $(a)_k$ the product of
$a,a+1,\ldots,a+k-1$ (empty product one), define
\[
 a_k=\frac{g_{d,k}}{N_d^k}
 =\frac{(1/2)_k(1/d)_k(1-1/d)_k}{(k!)^3},\quad
 h_k=a_k z^k,\quad S=\sum_{k=0}^{p-1}h_k .
\]
The equality follows by taking consecutive ratios and checking
$a_0=1$. Denote by $K,M,C$ the sums with respective additional factors
$k,k^2,1/(k+1)$ and write $C^-$ for $C$ with $k=p-1$ omitted.
Use subscripts and a base, as in $M_d(b)$, when switching parameters.

\begin{proposition}[Finite product]\label{prod}
If $p>d$ is an odd prime, $p\nmid N_d$ and $z\in\Zp^\times$, then
\begin{equation}\label{eq:product}
 SC^-\equiv S^2+A K^2+p^2\pmod{p^3},\qquad
 A=\frac{z-1}{z\sigma}.
\end{equation}
The assumptions include $p\nmid d-1$ so that $\sigma$ is a unit. Suppose $p\mid S$,
$C$ is a unit, and either $z=1$ or $p\mid K$. Then $p^2\mid S$.
For $\epsilon=\pm1$ put $c=\epsilon C\bmod p$, and, if $z\ne1$,
$\kappa=\epsilon K/p\bmod p$. In $\Fp$ we have
\begin{equation}\label{digit}
 \epsilon S/p^2=(1+A\kappa^2)/c
\end{equation}
where the numerator means $1$ if $z=1$.
\end{proposition}
\begin{proof}
Temporarily treat $z$ as an indeterminate and use
$\theta=z\,d/dz$. The recurrence
\[
 (k+1)^3 h_{k+1}=z(k+1/2)(k^2+k+\sigma)h_k
\]
gives two exact formulas. Divide by $k+1$ and use
\[
 (k+1/2)(k^2+k+\sigma)/(k+1)
 =k^2+k/2+\sigma-\sigma/(2(k+1)).
\]
Summing with and without the division, and retaining the endpoint,
gives
\begin{align}
 p^2h_p&=(z-1)M+zK/2+z\sigma S-z\sigma C/2,\label{tel}\\
 p^3h_p&=(z-1)\theta M+3zM/2+z(\sigma+1/2)K+z\sigma S/2.\label{third}
\end{align}
Consider $E=(1-1/z)(2SM-K^2)+SK+\sigma S^2$, a polynomial
since $K$ and $M$ vanish at zero. The equality
$\theta(2SM-K^2)=2S\theta M$ gives
\begin{align*}
 (\theta+1)E
 &=(2SM-K^2)+2(1-1/z)S\theta M\\
 &\quad +K^2+SM+(1+2\sigma)SK+\sigma S^2\\
 &=2p^3a_p z^{p-1}S
\end{align*}
by \eqref{third}. The operator multiplies $z^j$ by $j+1$. Thus
\[
 E=2p^3a_p\sum_{k=0}^{p-1}\frac{a_k z^{p-1+k}}{p+k}
 \equiv 2p^2a_p z^{p-1}\pmod{p^3}.
\]
Only $k=0$ has a nonunit denominator. Lucas' theorem on each binomial
in $g_{d,p}$ and Fermat's theorem give $a_p\equiv a_1=\sigma/2\bmod p$.
At $k=p-1$ the factor $(k+1/2)(k^2+k+\sigma)$ is
$-\sigma/2\bmod p$, so $h_{p-1}\equiv-p^3z^{p-1}\bmod p^4$.
Consequently $C^-=C+p^2 z^{p-1}\bmod p^3$.
Multiplying \eqref{tel} by $2S/(z\sigma)$ and rearranging gives
\[
 SC-S^2-AK^2=E/\sigma-2p^2a_p z^{p-1}S/\sigma .
\]
The last term cancels the endpoint correction for $C^-$, proving
\eqref{eq:product} since $z^{p-1}\equiv1\bmod p$. Reducing first
modulo $p^2$ shows $p^2\mid S$ under the stated assumptions.
Dividing by $p^2$ and then reducing modulo $p$ proves \eqref{digit}.
\end{proof}

Two consequences of \eqref{tel} will be useful. When $S=K=0$ in
$\Fp$, $C=2AM$ there. At $z=1$, $C=K/\sigma+2S$ modulo $p^2$.
This second formula retains the linear moment at the ramified point.

\section{Rational changes of parameter}\label{sec:pull}
Write $F_d(T)=\sum_{k\ge0}g_{d,k}T^k$ and
$P_d(T)=\sum_{k=0}^{p-1}g_{d,k}T^k$. We need the following maps,
whose arguments are reciprocals of bases.
\[
 \begin{aligned}
 I(x)&=\frac{x}{(1+256x)^3},&
 T(x)&=\frac{x}{(1+64x)^2},\\
 U(x)&=\frac{x}{(1+27x)(1+243x)^3},&
 V(x)&=\frac{x^3}{(1+27x)(1+3x)^3},\\
 Z(x)&=\frac{x^2}{64(4-x)^3},&
 L(x)&=\frac{x}{(1+27x)^2}.
 \end{aligned}
\]

\begin{lemma}\label{pull}
For each row of the table, the indicated identities hold as power
series at zero and as rational functions in characteristic $p> 3$,
respectively:
\[
 F_6(l)=a^{1/2} F_d(r),\qquad P_6(l)=a^{(1-p)/2}P_d(r)\pmod p .
\]
The square root has constant coefficient one.
\[
\begin{array}{c|c|c|c}
 l&r&d&a\\\hline
 I&T&4&(1+256x)/(1+64x)\\
 U&V&6&(1+243x)/(1+3x)\\
 Z&x/64&2&1-x/4\\
 U&L&3&(1+243x)/(1+27x)
\end{array}
\]
\end{lemma}
\begin{proof}
For a variable $z$, the solution $y(0)=1$ of
\[
 z(1-z)y''+(1-3z/2)y'-\sigma y/4=0
\]
has square $F_d(z/N_d)$. Indeed
$(1-z)\theta^2y=z(\theta y/2+\sigma y/4)$.
Differentiating this last equality and inserting it in
$\theta^3(y^2)=6\theta y\,\theta^2 y+2y\theta^3y$ gives
$\theta^3(y^2)=z(\theta+1/2)(\theta^2+\theta+\sigma)y^2$.
The recurrence of Section~\ref{sec:identity} determines the square.

For $z=z(x)$ the equation becomes $Y''+P Y'+Q_0Y=0$, where
\[
 P=\frac{(1-3z/2)z'}{z(1-z)}-\frac{z''}{z'},\qquad
 Q_0=-\frac{\sigma(z')^2}{4z(1-z)} .
\]
Use subscripts $l,r$ for the two maps $1728l,N_d r$ and their
respective signatures. For $b_0=a'/(4a)$ substitution gives
$P_l+2b_0=P_r$ and $Q_{0,l}+P_l b_0+b_0'+b_0^2=Q_{0,r}$.
Here are the simplified expressions on both sides, with
$D_j=1+jx$:
\[
\begin{array}{c|c|c|c}
 d& b_0 &P_r&Q_{0,r}\\ \hline
4&48/(D_{64}D_{256})&1/x&-12/(xD_{64}^2)\\
6&60/(D_3D_{243})&(81x^2+42x+1)/(xD_3D_{27})&-540x/(D_3D_{27})^2\\
2&1/(4(x-4))&(3x-2)/(2x(x-1))&1/(16x(x-1))\\
3&54/(D_{27}D_{243})&1/x&-6/(xD_{27}^2)
\end{array}
\]
Thus $a^{1/4}Y_r$ solves the left equation. At zero $P_l$ has
residue one and $Q_{0,l}$ at most a simple pole, so the coefficient
of order $j>0$ is determined with divisor $j^2$ in characteristic zero.
Equality follows from the constant terms, and squaring proves the first identity.

For $k=pn+i$, $0\le i<p$, Lucas' theorem gives
$g_{d,k}\equiv g_{d,n}g_{d,i}\bmod p$. In the products above
the first carry at the units place in forming $2i$, then $3i$ or
$4i$, then $6i$ when required, forces the same binomial to vanish
on both sides. Without a carry the digit products separate.
Hence $F_d(T)\equiv P_d(T)F_d(T^p)$.
Divide the first identity at $x$ by that at $x^p$ in
$\Fp[[x]]$. The multiplier becomes $a^{(1-p)/2}$, since $\sqrt{a(x^p)}=(\sqrt{a(x)})^p$ in characteristic $p$. Clearing denominators proves the
rational identity, allowing specialization away from its poles.
\end{proof}

When $l$ is a local parameter, set $\partial=(l/l')\,d/dx$ and
$\rho=\partial\log r$, where the logarithmic derivative denotes
$r'/r$ times $l/l'$. If $P_d(r)$ and its first logarithmic derivative
vanish at the point, the twice differentiated identity reads
\begin{equation}\label{transport}
 M_6(1/l)=a^{(1-p)/2}\rho^2 M_d(1/r)\quad\text{in the residue field}.
\end{equation}
Indeed the terms containing derivatives of the multiplier or of
$\rho$ carry one of the two vanishing factors. When $\rho$ is a
unit the same reasoning gives the implication in reverse by first
taking the constant and linear terms. At $\rho=0$ the extra term
$a^{(1-p)/2}(\partial\rho)K_d(1/r)$ must be retained.

\section{Discriminant minus eight}\label{sec:eight}
We prove Theorems~\ref{A} and~\ref{B}. Sun and Ye
\cite[Theorems~1.4, 1.5, 1.9 and 1.15]{SY} give the four split
evaluations with exactly the indicated characters. In their half sum
for $d=2$, the terms $(p-1)/2<k<p$ that we add are multiples of $p^3$,
since the addition $k+k$ carries and the binomial is cubed.
At $p=3$ one can also check $S_2(-64)=11\bmod 27$ directly.
For the remainder suppose $p\equiv5,7\bmod8$.

\subsection{The ramified point}
Let $h=(p-1)/2$, $f=\lfloor p/8\rfloor$ and
$B=(5-4e)\binom{h}{f}^2$. For $p>7$ we first prove
\begin{equation}\label{base8}
 S_4(256)=0,\qquad K_4(256)=-B/16,\qquad C_4(256)=-B/3
 \quad\text{in }\Fp .
\end{equation}
The linear evaluation is Sun's \cite[Theorem~4.4]{SunK} reduced
modulo $p$, since all the corrections to $R_2(p)$ disappear there.
For the constant, set $m=\lfloor p/4\rfloor=2f+1$. The normalized
quartic polynomial satisfies
\[
 P_4\big(4t(1-t)/256\big)
 =\left(\sum_{k=0}^m\frac{(-m)_k(m+1)_k}{(k!)^2}t^k\right)^2
 \quad\text{in }\Fp[t].
\]
Indeed the equation for $y$ in Lemma~\ref{pull} after
$z=4t(1-t)$ becomes $t(1-t)y''+(1-2t)y'-\sigma y=0$.
Its regular solution has coefficients $(1/d)_k(1-1/d)_k/(k!)^2$.
At $d=4$ the two parameters reduce to $-m,m+1$ in some order.
Both sides have degree at most $2m<p$ after reduction, so comparison
through degree $p-1$ proves the identity. The polynomial inside the
square is $(d/dt)^m(t^m(1-t)^m)/m!$, by expansion, and is odd about
$1/2$. It vanishes there. The last equality of \eqref{base8} follows
from \eqref{tel}. Since $C_4$ is a unit and $z=1$,
Proposition~\ref{prod} gives $S_4(256)/p^2=-3/B$ modulo $p$.

To recover Sun's normalization use
$Q=\binom{2f+1}f$ and $\binom hf\equiv(-4)^{-f}\binom{2f}f\bmod p$.
Thus
\[
 \frac{B}{Q^2}=(5-4e)16^{-f}
 \left(\frac{f+1}{2f+1}\right)^2
 =\begin{cases}-9&p\equiv5\pmod8,\\2&p\equiv7\pmod8.\end{cases}
\]
Indeed $2^{4f}=2^{(p-1)/2}/2^{(r-1)/2}$ for $r=p-8f$, giving
$-1/4,1/8$, and $f=-r/8$ gives the two squared fractions
$9/4,1/36$. This yields $R_p$.

\subsection{Transport to the sextic and central periods}
Apply the first row of Lemma~\ref{pull} at $x=1/64$.
There $I=1/8000$, $T=1/256$, and $a=5/2$ has character
$-\chi$ because $(-2/p)=-1$. With $D=x\,d/dx$,
\[
 D\log I=\frac{1-512x}{1+256x},\quad
 D\log T=\frac{1-64x}{1+64x},\quad
 \rho=0,\quad \partial\rho=\frac{-1/2}{(-7/5)^2}=-25/98 .
\]
The constant and first logarithmic derivative of the left side vanish
modulo $p$ by \eqref{base8} and ramification. The second gives
\[
 \chi M_6(8000)=25K_4(256)/98 .
\]
For $z=27/125$ we have $2A=-784/15$, so
$\chi C_6(8000)=5B/6$ by \eqref{tel}.

For the third row take $x=-1$. Then $Z=1/8000$,
$a=5/4$ has character $e\chi$, and
$D\log Z=(8+x)/(4-x)$ gives $\rho=5/7$.
The constant and linear terms give $S_2(-64)=K_2(-64)=0$ modulo $p$.
By \eqref{transport},
\[
 eM_2(-64)=\frac{49}{25}\chi M_6(8000)=K_4(256)/2,
 \qquad e C_2(-64)=16eM_2(-64)=-B/2.
\]
Proposition~\ref{prod} now implies $p^2\mid S_2(-64)$.
The van Hamme--Mortenson evaluation \cite{Mort,ZW}
is $S_2(-64)+4K_2(-64)\equiv ep\bmod p^2$.
Hence $\kappa=1/4$, $1+A\kappa^2=1+8/16=3/2$ and
$e S_2(-64)/p^2=-3/B$. For $p=5,7$ direct summation gives
$50\bmod125$ and $245\bmod343$, respectively, for the untwisted sums.
Here $Q=1$ and the two answers are $25/3$ and $3\cdot49/2$
in their residue rings. This proves Theorem~\ref{A}, including $p=71$.

\subsection{The second quartic base}
Assume now $p\ne71$. In the following change of parameter also set
aside $23,29,47,53$. Choose $w^2=6$ over $\overline{\Fp}$ and put
\[
 h_0=(5-2w)/729,\qquad g_0=(4801+1960w)/64 .
\]
Use the second row followed by the first row of Lemma~\ref{pull}.
The required identities are
\begin{align*}
 U(h_0)&=1/8000,\quad V(h_0)=I(g_0),\quad T(g_0)=28^{-4},\\
 a_*&=\frac{1+243h_0}{1+3h_0}\frac{1+256g_0}{1+64g_0}
 =\frac{405}{98}=\frac52(9/7)^2,\\
 \rho_*&=\frac{D\log V(h_0)}{D\log U(h_0)}
 \frac{D\log T(g_0)}{D\log I(g_0)}=\frac{100w}{147}.
\end{align*}
For verification, the two additional logarithmic derivatives are
$1-27x/(1+27x)-729x/(1+243x)$ for $U$ and
$3-27x/(1+27x)-9x/(1+3x)$ for $V$.
Substituting and replacing $w^2$ by $6$ gives the norms of
$D\log U,D\log V,D\log I,D\log T$ at the two points as
\[
 -882/625,\quad 7521598/960625,\quad -76751/38425,\quad -2400/2401.
\]
Here $76751=23\cdot47\cdot71$, $7685=5\cdot29\cdot53$,
$7521598=98\cdot76751$. The norms of $1+3h_0$ and $1+64g_0$
are $8\cdot5\cdot29\cdot53/3^{10}$ and $4\cdot7^4$.
The remaining denominators are units by $U(h_0)=1/8000$,
$V(h_0)=I(g_0)$ and the unit norms of $h_0,g_0$.
These computations justify both differentiations before specializing.
Since the sextic constant and first derivative vanish, the two
comparisons in succession show that the same is true for the quartic
period. The multiplier is $-\chi$, so
\[
 \chi M_6(8000)=-\rho_*^2M_4(28^4),\qquad
 C_4(28^4)=-25600M_4(28^4)=-147B .
\]
The last step uses $\rho_*^2=20000/7203$ and \eqref{base8}.

\subsection{Linear terms and the resulting digits}\label{weights}
We spell out the use of the Ramanujan evaluations. In the notation
of \cite[Theorems~1--2]{CDLNS}, if $z=4t(1-t)$ and the CM curve
is supersingular, the normalized weight $1+\alpha k$ gives
\[
 S_d(b)+\alpha K_d(b)\equiv-\leg{1-z}p\pmod{p^2},
 \qquad S_d(b)\equiv0\pmod{p^2}.
\]
Here CM means complex multiplication. The following values of
$1/\alpha$ come from \cite[Tables~3--4]{CC} after division by
the constant coefficient. The final row is for Section~\ref{sec:twelve}.
\[
\begin{array}{c|r|c|c|c|c}
 d& b&z&1/\alpha&1-z&\text{CM field}\\\hline
6&8000&27/125&3/28&98/125&\mathbb Q(\sqrt{-2})\\
4&28^4&1/2401&3/40&2400/2401&\mathbb Q(\sqrt{-2})\\
6&54000&4/125&1/11&121/125&\mathbb Q(\sqrt{-3})
\end{array}
\]
Each parameter lies in $(0,1)$. In the first two rows $p>7$, in the
last $p>5$, $p\ne11$. Thus $z,\alpha,1-z$ are units and adjoining
$\sqrt{1-z}$ is unramified. For signature six the equation
$y^2+xy=x^3-t/432$ has discriminant $t(1-t)/432$ and invariant
$1728/z$. The CM points in the first and last rows are
$\tau=i\sqrt2,i\sqrt3$ respectively, as in \cite[Table~3]{CC}.
For signature four the equation $y^2=x(x^2+x+t/4)$ has
discriminant $t^2(1-t)$ and invariant
$64(4-3t)^3/(t^2(1-t))$. At $t=1/(1+64g_0)$ this invariant
is $1/I(g_0)=1/V(h_0)$, which is $3$-isogenous to $1/U(h_0)=8000$.
Indeed $1/U(u)$ and $1/V(u)$ are $j(\tau)$ and $j(3\tau)$ on
$X_0(3)$, as derived in Section~\ref{sec:gross}. The other choice
$1-t$ gives a $2$-isogenous curve: the quotient by $(0,0)$ has
equation $y^2=x(x^2-2x+1-t)$, which after scaling has the indicated
parameter. Thus both choices have the asserted field. All these
curves have good reduction. Inertness gives supersingularity by the
CM reduction criterion. In these rows one can also read it off from
the zero constant term modulo $p$, since the ordinary alternative
of \cite[Theorem~2]{CDLNS} is a unit.

For $8000$ the character of $98/125$ is $-\chi$, and for
$28^4$ that of $2400/2401$ is $(6/p)$. Substitution in \eqref{digit}
now gives the following entries in $\Fp$.
\[
\begin{array}{r|c|c|c|c|c}
 b &\epsilon&A&\kappa^2&1+A\kappa^2&\epsilon S_d(b)/p^2\\\hline
8000&\chi&-392/15&9/784&7/10&21/(25B)\\
28^4&1&-12800&9/1600&-71&71/(147B)
\end{array}
\]
Multiplication by $-25/7$ and $-441/71$ gives $-3/B$ in both rows.
At the four exceptional primes the recurrence of
Section~\ref{sec:identity} gives the following residues modulo $p^3$.
The three middle columns are unscaled. The last is the result of
applying either multiplier including its character.
\[
\begin{array}{r|r|r|r|r}
 p&S_4(256)&S_4(28^4)&S_6(8000)&R_p\\\hline
23&3703&4232&5290&3703\\
29&15138&15979&14297&15138\\
47&88360&55225&37553&88360\\
53&109551&129214&84270&109551
\end{array}
\]
In detail, initialize $h_0=1$ in the summand notation, and for
$0\le k<p-1$ multiply by
$N_d(2k+1)(dk+1)(dk+d-1)/(2d^2 b(k+1)^3)$ in
$\mathbb Z/p^3\mathbb Z$, adding each term. All denominators are
units. This completes Theorem~\ref{B}. The exclusion at $71$ matters:
there $S_4(28^4)=0\bmod71^3$ and division by $71$ would require
one further digit.

\section{Discriminant minus twelve}\label{sec:twelve}
For $p\equiv1\bmod3$ the two evaluations in Theorem~\ref{C}
are \cite[Theorems~1.6 and 1.14]{SY}. For $p\equiv2\bmod3$, put
$B_3=\binom{(p-1)/2}{(p-5)/6}^2$. Sun
\cite[Theorem~2.9 and (2.20)]{SunM} gives
\[
 S_4(-144)\equiv0\pmod{p^2},\quad K_4(-144)\equiv-p/5\pmod{p^2},
 \; C_4(-144)\equiv4B_3/3\pmod p .
\]
The omitted endpoint in the last formula is zero modulo $p$ by the
proof of Proposition~\ref{prod}. Here $z=-16/9$ and $A=25/3$.
The numerator in \eqref{digit} is $1+1/3=4/3$, giving the desired
quotient $1/B_3$.

For $p\ne11$ take $x=-1/16$ in the first row of Lemma~\ref{pull}.
The data are $T=-1/144$, $I=1/54000$, $a=5$ and
$\rho=(-5/3)/(-11/5)=25/33$.
The two lower terms vanish, so $M_6(54000)=\psi(25/33)^2M_4(-144)$
modulo $p$. At the two bases the coefficients $2A$ in \eqref{tel}
are $50/3$ and $-2178/5$, respectively. Hence
\[
 \psi C_6(54000)=
 \frac{-2178/5}{50/3}\left(\frac{25}{33}\right)^2 C_4(-144)
 =-15C_4(-144)=-20B_3 .
\]
By Section~\ref{weights}, $S_6(54000)\equiv0\bmod p^2$ and
$\psi K_6(54000)/p\equiv-1/11\bmod p$, since
$\leg{121/125}=\psi$. Therefore
\[
 \psi S_6(54000)/p^2
 =\frac{1-(1089/5)/121}{-20B_3}=\frac1{25B_3}\quad\text{in }\Fp.
\]
At $p=11$ the two untwisted sums are $484$ and $605$ modulo
$1331$ by the finite recurrence, $B_3=25$, and $\psi=1$.
Indeed $25\cdot605\equiv484\equiv121/25\bmod1331$.
This proves Theorem~\ref{C}.

\section{The periods of discriminants \texorpdfstring{$-11$ and $-19$}{-11 and -19}}\label{sec:gross}

We treat the two inert calculations together. The comparison with a Fermat
curve for $q=19$ is due to Pineda Montoya and Men\dj u\v si\'c
\cite[Propositions 6.3--6.6]{PM19}. We explain the changes in the elliptic
model, the character orbit and the Tate twist at eleven. The argument
only requires a \emph{squared} Cartier coefficient.

Let $Q_q$ consist of the least positive representatives of the nonzero
squares modulo $q$, for $q=11,19$, and put
\[
 n=(q-1)/2,\qquad m=(n-1)/2,\qquad
 U_{q,p}=\prod_{a\in Q_q}\lfloor pa/q\rfloor ! .
\]
For an odd prime $p$ inert in $\mathbb Q(\sqrt{-q})$, the Legendre symbol
$(p/q)$ equals $-1$ by quadratic reciprocity. We first take $p>q$.
The only smaller inert primes greater than three are $7$ for $q=11$
and $13$ for $q=19$. These admit direct evaluation.

\subsection{A squared Cartier coefficient}
Let $f_q(x)=x^3+A_qx+B_q$ and let $E_q$ be the smooth projective model
of $y^2=f_q(x)$. We use
\[
\begin{array}{c|rr|r|c|c}
q&A_q&B_q&j_q&\ell_q&Q_q\\ \hline
11&-88/3&-1694/27&-32^3&3&1,3,4,5,9\\
19&-152&722&-96^3&4&1,4,5,6,7,9,11,16,17
\end{array}
\]
Indeed $-16(4A_q^3+27B_q^2)=-64q^3$ and $(-48A_q)^3/(-64q^3)=j_q$.
These are the singular moduli at $\tau_q=(1+i\sqrt q)/2$ for the full
rings of integers of class number one \cite[Table~5]{DGKY}.

\begin{lemma}\label{lem:grosscartier}
For $p>q$ inert, put $h=(p-1)/2$ and $B_0=[x^{p-2}]f_q(x)^h$.
Then
\[
 [x^{p-1}]f_q(x)^h=0,\qquad B_0^2 U_{q,p}^2=4q^2
 \quad\text{in }\mathbb F_p .
\]
\end{lemma}
\begin{proof}
\emph{The two period lines.}
Let $D_q$ be the smooth projective Fermat curve $x^q+y^q=1$.
For $1\le a<q$ let $b,c$ be the least positive representatives of
$\ell_qa,(\ell_q+1)a$ modulo $q$. Both multipliers belong to $Q_q$.
Write $a+b=c+q\delta_a$ and define
\[
 \lambda_a=\begin{cases}q&\delta_a=0,\\ c&\delta_a=1,\end{cases}
 \qquad \omega_a=\lambda_a x^{a-1}y^{b-q}\,dx .
\]
An index $-a$ means $q-a$. Under the automorphisms multiplying $x$ and
$y$ separately by $\zeta=\exp(2\pi i/q)$ these classes span the
character lines $(a,b)$ in first cohomology. Indeed the differentials
for all $a,b>0$ with $a+b<q$ give a basis of holomorphic forms by
adjunction, and the opposite characters account for the antiholomorphic
space. To check nonvanishing on the opposite lines, let $a+b<q$,
$r=q-a-b$, $u=1/x$, $v=y/x$. Then
\[
 v^q=u^q-1,\qquad
 \omega_a=-qu^{r-1}v^{b-q}du,\qquad
 \omega_{-a}=-ru^{-r-1}v^{-b}du .
\]
The only possible poles are at infinity. The expansions of the powers
of $v$ use powers of $u^q$, so both residues vanish. A primitive
of $\omega_a$ times $\omega_{-a}$ has residue
$qv(0)^{-q}=-q$ at each of the $q$ points. The cup pairing is therefore
$\pm q^2$ in the algebraic trace convention. At $p>q$ the polar part
can be integrated over the valuation ring since $0<r<q$. Subtracting
its differential locally and using the primitive as transition function
gives an integral de Rham class. The unit pairing proves primitivity.
After adjoining $\zeta$ over $\mathbb Z_p$ the character projectors are
integral as their denominators divide $q^2$.

Write $\Omega_+$ for the exterior product in increasing order of the
$\omega_a$, $a\in Q_q$, and $\Omega_-$ for the product with all indices
negated in that same order. Since $\sum_{a\in Q_q}a=mq$ by the two
lists above, $\sum_{a\in Q_q}\delta_a=m$. Thus the Hodge types are
$(m+1,m)$ and $(m,m+1)$.

On $E_q$ let $\eta=dx/y$ and take $\nu=(x+d)\eta$ on the opposite
complex multiplication eigenspace to $\eta$. Here $d\in\mathbb Q$.
Indeed the action of $\sqrt{-q}$ on cohomology has distinct eigenvalues,
and Galois conjugation changes the endomorphism at most by sign.
It preserves the holomorphic line and hence also the other eigenline.
Normalizing the coefficient of $x\eta$ to one proves rationality.
At infinity the parameter $u=-x/y$ gives leading terms $2\,du$ and
$2u^{-2}du$ for $\eta$ and $x\eta$, giving cup pairing $\pm4$. They
form an integral basis at $p>q$ by the same polar primitive argument.
The CM endomorphism extends after base change to a valuation ring of
good reduction by the N\'eron mapping property. The two eigenvalues
differ by a unit, so projection of $x\eta$ along $\eta$ to the second
line is integral. In particular $d\in\mathbb Z_p$.

\emph{The rational comparison.}
Let $\alpha,\beta$ be the two order-$q$ automorphisms of the Fermat curve.
The path from $(0,1)$ to $(1,0)$ in the first quadrant becomes a
cycle $\gamma$ after applying $(1-\alpha_*)(1-\beta_*)$, since each
endpoint is fixed by one automorphism. Normalize the Betti vector $e_a$
of character $(a,b)$ by $e_a(\gamma)=(1-\zeta^a)(1-\zeta^b)$.
Integration with the substitution $x^q=t$ gives the comparison
\[
 \omega_a\longmapsto
 \frac{\lambda_a}{q}\,\mathrm{B}(a/q,b/q)e_a
 =\frac{\Gamma(a/q)\Gamma(b/q)}{\Gamma(c/q)}e_a .
\]
For $\delta_a=1$ the factor $c/q$ cancels the shift in the gamma
denominator. These nonzero periods justify the normalization. The
automorphisms act on rational Betti cohomology and $\gamma$ is integral.
Thus $e_a$ is defined over $\mathbb Q(\zeta)$ and the coefficient
automorphism $\zeta\mapsto\zeta^j$ sends $e_a$ to $e_{ja}$.
Denote their ordered products by $e_+,e_-$ as above. Since both
multipliers permute each coset, the comparison becomes
\[
 \Omega_\pm\longmapsto G_\pm e_\pm,\qquad
 G_\pm=\prod_{a\in\pm Q_q}\Gamma(a/q)
\]
with positive representatives. Multiplication by a square permutes
each list evenly because the square subgroup has odd order. Negation
exchanges the two ordered products. The coefficient field of the pair
is therefore contained in $\mathbb Q(\sqrt{-q})$, with the two vectors
interchanged by its nonidentity automorphism.

Choose a lattice basis in which $\eta$ corresponds to $W e$,
$e=(1,\tau_q)$, and $\nu$ to $W'\bar e$. The map sending
$e,\bar e$ to $e_+,e_-$ times the Betti Tate generator gives a rational
Hodge morphism
\[
 T:H_B^1(E_q)\longrightarrow
 (\textstyle\bigwedge^n H_B^1(D_q))(m).
\]
Rationality follows from the matching coefficient actions and the twist
changes the types to $(1,0),(0,1)$. Omitting de Rham Tate bases, it takes
$\eta,\nu$ to $u_0\Omega_+,v_0\Omega_-$, respectively, where
\[
 u_0=(2\pi i)^m W/G_+,\qquad v_0=(2\pi i)^m W'/G_- .
\]
We need the rationality of $T^{\otimes 2}$. The class-number-one
Chowla--Selberg formula \cite[(22)]{CS} and reflection give
\[
 G_+/G_-=2\pi q\,|\eta_D(\tau_q)|^4,\qquad
 G_+G_-=(2\pi)^n/\sqrt q ,
\]
where $\eta_D$ denotes Dedekind's eta function. The second identity
uses $\prod_{a\in Q_q}2\sin(\pi a/q)=\sqrt q$, obtained by pairing
opposite indices in $\prod_{a=1}^{q-1}(1-\zeta^a)=q$.
The lattice for $dx/(2y)$ has basis $W/2,W\tau_q/2$. Its discriminant
and fourth invariant are
\[
 -64q^3=(4\pi/W)^{12}\eta_D(\tau_q)^{24},\qquad
 -48A_q=(4\pi/W)^4 E_4(\tau_q),
\]
with $E_4$ normalized to have constant term one.
Here $E_4(\tau_q)$ is real and its cube is
$j_q\eta_D(\tau_q)^{24}>0$ by the product formula for $\eta_D$.
Thus $W^2=\pm|W|^2$, and the first invariant gives
$|W|=4\pi|\eta_D(\tau_q)|^2/(\sqrt 2\,q^{1/4})$.
The period determinant is $WW'(\bar\tau_q-\tau_q)=\pm4(2\pi i)$
by the cup product. Substitution, using $n=2m+1$, gives
\[
 u_0^2=\pm 2/q,\qquad u_0v_0=\pm4,\qquad v_0^2/u_0^2=4q^2 .
\]
In particular the entire tensor square has a rational de Rham matrix.

We spell out why this gives compatibility with a single crystalline
Frobenius. Passing to the Jacobian of $D_q$, using the alternating
projector, the K\"unneth decomposition and $H^1(E_q)^\vee=H^1(E_q)(1)$,
the tensor is a rational Hodge class in a summand of
\[
 H^{2n+2}(E_q^2\times\operatorname{Jac}(D_q)^{2n})(n+1).
\]
The two dual factors supply two twists in addition to $2m$.
Deligne's theorem \cite{Deligne} makes this class absolute Hodge.
The comparison theorem of Blasius \cite{Blasius} identifies its
\'etale image with the computed de Rham tensor under $p$-adic de Rham
comparison. The latter tensor has rational coordinates on models over
$\mathbb Q$, so its scalar extension with coefficient one is fixed by
the local Galois group. Equivariance and injectivity of extension of
scalars imply the same for the \'etale tensor. Good reduction of both
curves at $p>q$ and crystalline comparison compatible with de Rham
comparison \cite{Faltings} now show that the matrix intertwines
crystalline Frobenius, with the factor $p^{-2m}$ from the target twist.

\emph{Reduction of Frobenius.}
Write $\Phi$ for crystalline Frobenius on first cohomology, identified
with the de Rham module of the lift. Its cup multiplier is $p$.
Modulo $p$ we use Cartier adjunction
\[
 \langle\Phi w,\xi\rangle=\langle w,\mathcal C\xi\rangle
 \qquad\text{over }\mathbb F_p .
\]
Indeed, under crystalline reduction \cite[Theorem~7.1]{BO} the pullback
on the de Rham complex kills differentials and raises a \v Cech
transition function $g$ to $g^p$. The pairing with $\xi$ uses the
residues of $g^p\xi$. Subtracting the differential of a local polar
primitive leaves these residues unchanged since $d(g^p)=0$. Now use
$\operatorname{res}(g^p\xi)=\operatorname{res}(g\mathcal C\xi)^p$
and trace to $\mathbb F_p$. The polar terms are exact locally, so
$\mathcal C\xi$ is regular.

For $1\le i<q$ set $n_i=\lfloor pi/q\rfloor$ and $i'=pi-qn_i$.
The line of $\omega_a$ goes to that of $\omega_{a'}$ under $\Phi$ by
functoriality and semilinearity after adjoining $\zeta$. Its matrix
coefficient lies in $\mathbb Z_p$ since the forms themselves are defined
there. For $\delta_a=0$ one has $n_c=n_a+n_b+\delta_{a'}$ and
\[
 \omega_{a'}=\lambda_{a'}x^{pa-qn_a-1}(y^{b-q})^p
               (1-x^q)^{p-1-n_b}dx .
\]
Only index $n_a$ in the expansion gives exponent $-1$ modulo $p$.
Hence
\[
 \mathcal C\omega_{a'}=D_a\omega_a,\qquad
 D_a=\frac{\lambda_{a'}}q(-1)^{n_a}\binom{p-1-n_b}{n_a}
     =\pm\frac{n_c!}{n_a!n_b!}\quad\text{in }\mathbb F_p .
\]
The extra multiplier when $\delta_{a'}=1$ is $c'/q=-n_c$ in
$\mathbb F_p$. The pairing with $\omega_{-a}$ and adjunction give
a unit $\pm D_a$ modulo $p$ on the opposite line, because both cup
pairings equal $\pm q^2$. The multiplier $p$ on cups gives $p$ times a
unit reducing to $\pm D_a^{-1}$ on the original line.
If $\delta_a=1$, use the opposite holomorphic index $-a$ instead.
Wilson's congruence $(p-1-n_i)!\equiv(-1)^{n_i+1}/n_i!\pmod p$ then
gives the uniform formula
\[
 \Phi\omega_a=p^{1-\delta_a}L_a\omega_{a'},\qquad
 L_a\equiv\pm n_a!n_b!/n_c!\pmod p .
\]
Inertness sends $Q_q$ to $-Q_q$. Taking products and using both
permutations of $Q_q$ gives
$\Phi\Omega_+=p^{m+1}L\Omega_-$, with
$L^2\equiv U_{q,p}^2\pmod p$, and $\Phi\Omega_-$ lies on the other line.
Apply the tensor comparison to $\eta^{\otimes2}$. Its image after
Frobenius is $p^{-2m}u_0^2p^{2m+2}L^2\Omega_-^{\otimes2}$.
Comparison of coordinates, then the same argument on the opposite
line and the cup multiplier, give
\[
 \Phi\eta=pV\nu,\qquad V^2=L^2/(4q^2),\qquad
 \Phi\nu=-V^{-1}\eta .
\]
The scalar $V$ is a unit. Pairing $\Phi\nu$ with $\eta$ and $\nu$
gives $\mathcal C\eta=0$ and $\mathcal C\nu=V^{-1}\eta$.
Finally $1/y=f_q(x)^h/y^p$ and $\deg(xf_q^h)<2p-1$, so Cartier on
$\eta$ and $x\eta$ reads off respectively the coefficients of degrees
$p-1$ and $p-2$ in $f_q^h$. This gives both assertions since
$\mathcal C(x\eta)=\mathcal C\nu$.
\end{proof}

\subsection{From the coefficient to three moments}
We write $\psi_{11}=(-2/p)$, $\psi_{19}=(-6/p)$ and
$z_q=1728/j_q$. Below, $M_d(b)$ is the second moment with multiplier
$k^2$ at base $b$. For clarity, the symbols $S_d,K_d,M_d,C_d$ in this
section have no character included.

\begin{proposition}\label{prop:grossdata}
For $p>q$ inert let $(d,b,\epsilon)$ run through the rows with that $q$.
In each case $S_d(b)\equiv0\pmod{p^2}$, and the last two columns are
computed in $\mathbb F_p$.
\[
\begin{array}{c|c|r|c|c|c}
q&d& b&\epsilon&\epsilon C_d(b)\, U_{q,p}^2&\epsilon K_d(b)/p\\ \hline
11&6&-32^3&\psi_{11}&-2816/15&15/154\\
19&6&-96^3&\psi_{19}&-14592/5&25/342\\
11&3&64&1&-22&3/11
\end{array}
\]
\end{proposition}
\begin{proof}
\emph{The sextic derivative.}
Write $z=4t(1-t)$ and define
\[
 H(t)=\sum_{k=0}^{\lfloor p/6\rfloor}
 \frac{(1/6)_k(5/6)_k}{(k!)^2}t^k,\qquad
 F(z)=\sum_{k=0}^{p-1}g_{6,k}(z/1728)^k .
\]
The rising product is $(a)_k=\prod_{j=0}^{k-1}(a+j)$.
Then $F(4t(1-t))=H(t)^2$ in $\mathbb F_p[t]$.
Indeed the full Gauss series $Y$ satisfies
$t(1-t)Y''+(1-2t)Y'-(5/36)Y=0$.
Putting $\theta=z\,d/dz$ gives
$(1-z)\theta^2Y=z(\theta Y/2+5Y/144)$.
Using $\theta^3(Y^2)=6(\theta Y)(\theta^2Y)+2Y\theta^3Y$
gives
\[
 [\theta^3-z(\theta+1/2)(\theta+1/6)(\theta+5/6)]Y^2=0.
\]
The recurrence and constant term one identify the full square in
characteristic zero. For $k<p$ the first zero modulo $p$ from the
factors $6j+1,6j+5$ occurs at $k=\lfloor p/6\rfloor+1$ in both series.
Comparing the coefficients through degree $p-1$ therefore suffices,
since the polynomials have degrees at most $2\lfloor p/6\rfloor$.

Put $s=1-2t$ and
\[
 f=X^3-X/48+s/864,\qquad
 A=[X^{p-1}]f^h,\qquad B=[X^{p-2}]f^h,\qquad h=(p-1)/2 .
\]
Translation $X=x+1/12$ preserves $A$ modulo $p$, since
$\binom{j}{p-1}\equiv0$ for $p\le j<2p-1$ and $3h<2p-1$.
The translated cubic is $x^3+x^2/4-t/432$, whence
\[
 A=4^{-h}\sum_{0\le j\le h/3}
 \binom h{3j}\binom{3j}j(-64t/432)^j=H(t).
\]
Indeed $4^h=1$, $h=-1/2$ in $\mathbb F_p$, and the ratio of successive
coefficients is $(j+1/6)(j+5/6)/(j+1)^2$.
With $g=-2X^2-sX/6+1/36$, multiplication gives
\[
 -\tfrac12t(1-t)\partial_tf
 =(X-s/12)f+f\partial_Xg-\tfrac12g\partial_X f.
\]
Multiply by $f^{h-1}$ and extract degree $p-1$. The last two terms
become $\partial_X(g f^h)$ and contribute zero. Thus
$t(1-t)H'(t)=B-sH(t)/12$.

Now choose either root of $4t(1-t)=z_q$ in an algebraic closure of
$\mathbb F_p$.  Write $L_{11}=22$, $L_{19}=114$. Choose $k$ with
\[
 k^4=-1/(48A_q)=1/(64L_q),\qquad k^6=s/(864B_q).
\]
These equations are compatible since the cube of the first right
side equals the square of the second, using $s^2=1-z_q$.
Then $f(k^2x)=k^6 f_q(x)$, so Lemma~\ref{lem:grosscartier} gives
$H(t)=0$, $B=k^{p+1}B_0$ and
\[
 B^2=\frac{(L_q/p)}{64L_q}\,B_0^2
     =-\frac{\psi_q}{64L_q}\,\frac{4q^2}{U_{q,p}^2}.
\]
The sign follows from $L_{11}=(-2)(-11)$, $L_{19}=(-6)(-19)$ and
inertness. Neither $1-z_{11}=539/512$ nor $1-z_{19}=513/512$ vanishes
in its stated range. Since $\theta=t(1-t)s^{-1}d/dt$,
the square identity gives $S_6(j_q)=K_6(j_q)=0$ in $\mathbb F_p$
and $M_6(j_q)=2B^2/(1-z_q)$.

Whenever $S_d=K_d=0$ modulo $p$, summing the differences
$(k+1)^2g_{d,k+1}/b^{k+1}-k^2g_{d,k}/b^k$ gives
\[
 C_d(b)=\frac{2(z-1)}{z\sigma}M_d(b)\quad\text{in }\mathbb F_p,
 \qquad z=N_d/b,\quad \sigma=(d-1)/d^2 .
\]
In fact their sum is $p^2g_{d,p}/b^p$, and the shifted factor after
division by $g_{d,k}/b^k$ is $z(k^2+k/2+\sigma-\sigma/(2(k+1)))$.
Consequently
\[
 \psi_q C_6(j_q) U_{q,p}^2
 =-\frac{4\psi_q B^2 U_{q,p}^2}{z_q(5/36)}
 =\frac{q^2}{4 L_q z_q(5/36)} .
\]
Substitution of $-27/512$ and $-1/512$ gives the first two entries.

\emph{The cubic change of parameter.}
For a variable $u$ set
\[
 t_3=\frac{u}{(1+27u)^2},\quad
 t_6=\frac{u}{(1+27u)(1+243u)^3},\quad a=\frac{1+243u}{1+27u}.
\]
Write $F_d(T)=\sum_{k\ge0}g_{d,k}T^k$ and
$P_d(T)=\sum_{k<p}g_{d,k}T^k$. Then $F_6(t_6)=\sqrt a\,F_3(t_3)$
with the root of constant term one. For a derivation use
$u=(\eta_D(3\tau)/\eta_D(\tau))^{12}$ and the parametrizations
in \cite[Appendix C, \S\S9.3--9.4]{Beukers}.
One has $t_3F_3(t_3)^3=(\eta_D(\tau)\eta_D(3\tau))^6$,
$1/t_6=j(\tau)$ and $F_6(t_6)^2=E_4(\tau)$.
For the middle identity, $u$ is a Hauptmodul on $X_0(3)$ with a
simple zero and pole at the two cusps. The proposed rational function
has poles of order one at infinity and three at zero, as does $j$.
At infinity, with $Q=\exp(2\pi i\tau)$, inserting
$u=Q\prod_{n\ge1}(1+Q^n+Q^{2n})^{12}$ gives
\[
 Q^{-1}+744+196884Q+21493760Q^2+864299970Q^3+O(Q^4).
\]
The difference has a zero of order at least four and pole degree at
most three, hence is zero. Taking sixth powers of the period quotient
now gives $j(\tau)t_3^2/u=a^3$.

By Lucas' congruence $F_d(T)=P_d(T)F_d(T^p)$ modulo $p$.
For $d=3,6$ the factors in $g_{d,k}$ successively form $2k,3k$ and,
for $d=6$, $6k$. A carry at the units digit in the first such addition
with a carry kills both the coefficient and its units-digit factor.
In the absence of carries Lucas applies factor by factor.
Taking the quotient of the formal series identities at $u$ and $u^p$
and clearing denominators gives
\[
 P_6(t_6)=a^{(1-p)/2}P_3(t_3)\quad\text{in }\mathbb F_p(u).
\]
Let $q=11$, $w^2=-11$, $u=(5+8w)/729$. At this point
\[
 t_3=1/64,\quad t_6=1/j_{11},\quad a=5+w,\quad
 r=\frac{d\log t_3}{d\log t_6}=\frac{2(1+w)}{21}.
\]
All factors are units for $p>11$: the norm of $u$ is $1/729$,
the two denominators follow from the values of the parameters, and
$(d\log t_3/d\log u)^2=1-108t_3=-11/16$.
Choosing $\xi^2=-2$ gives $\sqrt a=(1-w)/\xi$. Since $w^p=-w$
and $\xi^p=\psi_{11}\xi$, the multiplier equals
$\psi_{11}(1-w)/(1+w)$ at the point.
The constant and linear terms in the polynomial comparison imply
$S_3(64)=K_3(64)=0$ modulo $p$, because the multiplier and $r$ are
units. Differentiating twice with respect to $\log t_6$ therefore gives
\[
 M_6(j_{11})=\psi_{11}\frac{1-w}{1+w}\,r^2 M_3(64)
            =\frac{16\psi_{11}}{147} M_3(64).
\]
The quotient of $2(z-1)/(z\sigma)$ for the sextic and cubic rows
is $392/5$, using $z=27/16$ and $\sigma=2/9$ in the cubic case.
Thus $\psi_{11} C_6(j_{11})=(128/15)C_3(64)$, giving the third entry.

\emph{The extra digit of the linear moment.}
We have shown $p\mid S_d,K_d$ and $p\nmid C_d$ in all three rows.
Reducing \eqref{eq:product} modulo $p^2$ now gives $p^2\mid S_d$,
since deleting the last summand of $C_d$ does not affect its reduction
modulo $p$. For the cubic row, Qi's theorem
\cite[Theorem~1.3, equation (1.2)]{Qi} gives
$11K_3(64)+3S_3(64)\equiv3p\pmod{p^3}$ with the full cutoff.
For the sextic rows take
$a_{11}=154/15$, $a_{19}=342/25$, the linear coefficients after
normalizing the constants in \cite[Table~3]{CC}.
Theorem~1 of \cite{CDLNS} gives
\[
 S_6(j_q)+a_q K_6(j_q)\equiv
 -\left(\frac{1-z_q}{p}\right)p=\psi_q p\pmod {p^2}.
\]
Indeed the parameters $z_q$ are rational of absolute value less than one,
both $a_q$ and $z_q$ are units, and $1-z_q$ is a unit. The corresponding
square-root extension is unramified. The curve
$y^2+xy=x^3-t/432$ has discriminant $t(1-t)/432$ and invariant $j_q$,
so has good supersingular reduction by inertness. The character sign
uses $1-z_{11}=22(7/32)^2$ and $1-z_{19}=114(3/32)^2$.
Dividing by the units gives the last column.
\end{proof}

\subsection{The ordinary branches}\label{subsec:grossordinary}

\begin{proposition}\label{prop:grossordinary}
For $q=11,19$ and an odd split prime $p$ write $4p=x^2+qy^2$.
In the respective ranges of the two conjectures,
\[
 \psi_q S_6(j_q)\equiv x^2-2p-p^2/x^2\pmod{p^3}.
\]
For $q=11$ this is also the value of $S_3(64)$.
\end{proposition}
\begin{proof}
The representations exist by class number one. The two sextic formulas
are Sun and Ye's \cite[Theorems 1.18--1.19, preprint numbering]{SY}.
For $q=11$, $p=3$ the two sums are both $13$ modulo $27$ and $x^2=1$.
We give the remaining cubic argument since the level-three form has zero
order exactly $1/3$, a boundary case in Beukers' method.

Put $\alpha=\tau_{11}/3$. Then $-1/\alpha=3\alpha-1$, so
$j(\alpha)=j(3\alpha)=-32768$. Use $u,t_3,t_6$ from the preceding
proof. The Fricke substitution $u\mapsto 1/(729u)$ in $1/t_6$
gives $j(3\tau)=(1+27u)(1+3u)^3/u^3$. Clearing the denominators in
$j(\tau)+32768$ and $j(3\tau)+32768$ gives respectively
\[
 (729u^2-10u+1)(531441u^2+33534u+1),\qquad
 (729u^2-10u+1)(u^2+46u+1).
\]
The last factors have no common root, by elimination. Consequently
$(1+27u)^2=64u$ at $\alpha$ and $t_3(\alpha)=1/64$.

For $p>3$ choose the sign of $y$ such that
$\rho=(x+y\sqrt{-11})/2=c\alpha+d$ is a unit at the chosen place
above $p$, with $c=3y$ and $d=(x-y)/2$.
Since $\rho\bar\rho=p$, exactly one choice gives a unit.
Write $\Theta(\tau)=F_3(t_3(\tau))$. By
\cite[Proposition~5.1(i)--(iii) and Corollary~6.2]{Beukers},
the modular polynomial $T_p(X,T)$ and the formal quotient $V$ satisfy
\begin{align*}
 T_p(X,T)&\equiv X^p(A(T)+B(T)X)\pmod{p^3},\qquad B(T)\equiv1\pmod p,\\
 T_p(V,T)&=0,\qquad
 V=\Theta(\tau)/\Theta(p\tau)\equiv P_3(T)\pmod{p^3},
 \qquad T=t_3(\tau).
\end{align*}
Here the polynomial construction uses the sole zero of the form at
the pole of $t_3$ as in \cite[Appendix C, \S9.3]{Beukers}.
The coefficientwise truncation for this boundary case is precisely
Corollary~6.2 there. As $V$ has constant term one, this implies
$A+B P_3\equiv0\pmod{p^3}$ as polynomials.

For completeness we exhibit the unit root in the finite fibre.
Let $c'=-c$, $d'=d+c/3$. Then $c'\alpha+d'=\bar\rho$ and
$c'^2/3+dd'=p$. A common prime divisor of $c',d'$ divides $p$
and hence would divide $d$ as $p\ne3$, contradicting the last equality
modulo $p^2$. Choose integers $a,b$ with $ad'-bc'=1$.
Since $\alpha+\bar\alpha=|\alpha|^2=1/3$ and $3\mid c'$,
\[
 \frac{a\alpha+b}{c'\alpha+d'}=\frac{\alpha+k}{p},
 \qquad k=(a+b)c'/3+bd'\in\mathbb Z .
\]
The weight-two transformation on $\Gamma_0(3)$ gives
$\Theta((\alpha+k)/p)=\bar\rho^2\Theta(\alpha)$.
Thus the root $p^2\Theta(\alpha)/\Theta((\alpha+k)/p)$ of $T_p$
from \cite[proof of Theorems~1.15--1.16]{Beukers} is $\rho^2$.
At $T=1/64$, cancellation of this unit to power $p$ gives
$A(T)+B(T)\rho^2\equiv0\pmod{p^3}$.  Subtract the polynomial
congruence above and cancel $B(T)$ to obtain
$S_3(64)\equiv\rho^2\pmod{p^3}$.
Finally $x=\rho+p/\rho$ implies
$\rho^2=x^2-2p-p^2/\rho^2\equiv x^2-2p-p^2/x^2\pmod{p^3}$.
\end{proof}

\section{The factorial normalizations and the printed coefficients}\label{sec:finish}
We complete Theorem~\ref{D} and Corollary~\ref{E}. The split case is
Proposition~\ref{prop:grossordinary}. At inert primes $p>q$ insert
Proposition~\ref{prop:grossdata} in \eqref{digit}. Writing $U=U_{q,p}$ gives
\[
\begin{array}{c|c|c|c|c}
(q,d)& A & 1+A\kappa^2 & cU^2 & \epsilon S_d(b)/(p^2U^2)\\\hline
(11,3)&11/6 &25/22&-22&-25/484\\
(11,6)&2156/15 &26/11&-2816/15&-39\cdot25/(160\cdot484)\\
(19,6)&513\cdot36/5 &394/19&-14592/5&-985/138624
\end{array}
\]
For example $A=(1+512/27)36/5=2156/15$ in the middle row
and $1+(2156/15)(15/154)^2=26/11$.
The comparison with multiplier $160/39$ requires excluding $p=13$.
At $p=7$ the cubic and sextic sums for eleven are $245$ and $294$
modulo $343$. Here $\psi_{11}=-1$, $U_{11,7}\equiv5\bmod7$, and
$-25U_{11,7}^2/484\equiv5\bmod7$. At $p=13$ the untwisted sum
for nineteen is $338\bmod2197$. Here $\psi_{19}=-1$ and the
factorials at indices $0,2,3,4,4,6,7,10,11$ have product
$12\bmod13$, giving the signed quotient $-2$ modulo $13$.
These sums use the recurrence in Section~\ref{weights}.

There is a shorter route to Corollary~\ref{E} if one starts
from \cite[Theorem D, Lemma 6.1 and Propositions 6.2--6.6]{PM19}.
Write $S=\psi_{19}S_6(-96^3)$ and let $V$ be the sum with the same
sign and the additional denominator $2k-1$. The split formula is
already in that comparison. For $p>5$ inert, with $z=-1/512$,
$c=5/36$, $a=25/342$, the inputs are
\[
 SV\equiv \Delta p^2\pmod{p^3},\quad
 \Delta=2cz-2(1-z)a^2,\qquad V\equiv19/(12U_{19,p}^2)\pmod p .
\]
The last value is a unit, so $S$ is divisible by $p^2$. Dividing
the first relation by $p^2$ and then by $V$ modulo $p$ gives
$S/p^2\equiv(12/19)\Delta U_{19,p}^2$. Substitution gives
$(12/19)\Delta=-985/138624$. At $5$ the signed sum is $91\bmod125$,
which agrees with $W_5(1)$. The polynomial moments in
Corollary~\ref{nineteen} below likewise follow by shifting indices
in the earlier comparison. We claim no priority for either consequence.

To restore the binomials write $p=qf+r$ with $0<r<q$ and put
$n_i=\lfloor ip/q\rfloor$. For $1\le i<q$ one has
$n_{q-i}=p-1-n_i$ and
\[
 n_{q-i}!\,n_i!\equiv(-1)^{n_i+1}\pmod p,\qquad
 \frac{n_i!}{(if)!}\equiv
 \prod_{j=1}^{\lfloor ir/q\rfloor}(j-ir/q)\pmod p .
\]
The first identity is Wilson's theorem with the last $n_i$ factors
removed. The second follows by expanding the extra factors and
substituting $f\equiv-r/q$. For eleven replace the indices $5,9$
by the complementary indices $6,2$ in the denominator. For nineteen
replace $9,11,16,17$ by $10,8,3,2$. The signs disappear on squaring.
Consequently $U_{q,p}^2=D_q^2 v_{q,r}^2$ in $\Fp$, where
\[
 D_{11}=\frac{\binom{4f}{2f}}{\binom{3f}f\binom{6f}{3f}},\qquad
 D_{19}=\frac{\binom{6f}{3f}\binom{10f}{2f}}
 {\binom{6f}f\binom{10f}{3f}\binom{10f}{4f}}.
\]
Opening the binomials gives $D_q=\prod_{i\in I}(if)!/
\prod_{i\in J}(if)!$ for
\[
 (I,J)=(\{1,3,4\},\{2,6\})\quad\text{or}\quad
 (\{1,4,5,6,7\},\{2,3,8,10\})
\]
in that order. Define $v_{q,r}$ by the same quotient with $(if)!$
replaced by $\prod_{j=1}^{\lfloor ir/q\rfloor}(j-ir/q)$.
The evaluations at eleven are
\[
\begin{array}{c|ccccc}
 r&2&6&7&8&10\\\hline
 v_{11,r}&-11&-143/75&-187/279&-77/370&-319/1890\\
 -5v_{11,r}/22&5/2&13/30&85/558&7/148&29/756
\end{array}
\]
For example at $r=2$ the only nonempty factor is $1-12/11$ in
the denominator. The last row gives the five constants
inside the squared expressions $-p^2(-5v_{11,r}D_{11}/22)^2$.
At nineteen one obtains
\[
 v_{19,2}=(1-20/19)^{-1}=-19,\qquad
 v_{19,3}=\frac{1-21/19}{(1-24/19)(1-30/19)}=-38/55.
\]
Multiplying their squares by $-985/138624$ gives $-985/384$
and $-197/58080$. These are precisely the two constants of 4.23(ii).
This concludes the proofs of Theorem~\ref{D} and Corollary~\ref{E}.

\section{A second digit at discriminant eleven}\label{sec:aims}
Here we apply the comparison for discriminant $-11$ to Sun's further problem
\cite[Conjecture~5.33, pp.~2762--2763]{AIMS}.  The additional step
is the determination of one coefficient of a local Frobenius quotient.
Throughout this section $p$ is an odd prime different from $11$.
Put $\chi=(-2/p)$, $n_i=\lfloor ip/11\rfloor$, $r_0=p\bmod11$, and
\[
 R=\left(\binom{n_3}{n_1}\binom{n_6}{n_3}\bigg/\binom{n_4}{n_2}\right)^2 .
\]
We use the cubic kernel $h_k=g_{3,k}/64^k$ and the sextic kernel
$h_k^*=g_{6,k}/(-32)^{3k}$.  Unstarred sums run over $0\le k<p$
with the first kernel. Stars replace it by the second, without the
character. In addition to $S,K,M,C$ use $D,T$ for the multipliers
$(k+1)^{-2},(2k-1)^{-1}$ respectively.
All summands are reduced after cancellation.

\begin{proposition}[Reciprocal moments at eleven]\label{prop:aims}
With the row label $C,D,T$ on the left, respectively $C^*,D^*,T^*$ on the right before the twist, the following statements hold. Modulo $p$ one has
\[
 C\equiv \frac{R}{22}\begin{cases}
 25 &r_0=1,4,5,9,\\4&r_0=3,\\
 -100,-64,-4,-144,-36 &r_0=2,6,7,8,10,\ \text{respectively}.
 \end{cases}
\]
For a split prime write $4p=x^2+11y^2$ and $Y=y^2$.
Then the following table holds modulo $p^3$ in the first and last
rows and modulo $p^2$ in the middle row.
\[
\begin{array}{c|c|c}
 &\text{cubic}&\text{sextic, multiplied by }\chi\\ \hline
 C& -25Y/2+2p-p^2&-26Y+2p-\chi p^2\\
 D& -83Y/4+2p&148Y-(24+\chi)p\\
 T&23Y/4-7p/8-p^2/(8Y)&73Y/8-467p/256-37p^2/(512Y)
\end{array}
\]
For an inert prime, $SC\equiv25p^2/22\pmod{p^3}$, and modulo $p^2$
one has
\begin{align*}
 D&\equiv13C/2,& T&\equiv3C/4+3p/8,\\
 \chi C^*&\equiv128C/15-2p/5,&
 \chi T^*&\equiv-C/8-51p/256,\\
 \chi D^*&\equiv5888C/75+(608/25-\chi)p .
\end{align*}
\end{proposition}
We first establish the linear weight at ordinary primes, then the
comparison needed at inert primes. The two auxiliary calculations use
the parametrization in Proposition~\ref{prop:grossdata}.

\begin{lemma}\label{lem:aimssplit}
At split primes $p>5$,
\[
 \chi K^*\equiv\frac{15}{154}(p-\chi S^*)\pmod{p^3}.
\]
\end{lemma}
\begin{proof}
Retain $\alpha,\rho,k$ of Proposition~\ref{prop:grossordinary} and
the functions $t_3,t_6,a,u$ of Proposition~\ref{prop:grossdata}.
Use $t=t_3$, $s=t_6$, $\tau'=(\tau+k)/p$ and the modular roots
\[
 X_3=p^2\Theta(\tau)/\Theta(\tau'),\qquad
 X_6=p^4E_4(\tau)/E_4(\tau').
\]
Their values at $\alpha$ are $\rho^2,\rho^4$. Their ratio satisfies
$X_6/X_3^2=a(u(\tau))/a(u(\tau'))$ by the identity of the squared
periods. Since $\tau'=\gamma\alpha$ at $\tau=\alpha$ for the matrix
$\gamma$ constructed there, the derivative of $u(\tau')$ with respect
to $\tau$ at that point is $\bar\rho^2u'(\alpha)/p$ by modularity on
$\Gamma_0(3)$. The coordinate $s=1/j$ is unramified here because
$j$ is neither $0$ nor $1728$ and the CM order has no extra units.

In the modular polynomial argument of Proposition~\ref{prop:grossordinary}
the root and its derivative agree modulo $p^3$ with $P_3(t)$ and
$P_3'(t)$ at $t=1/64$. The same holds for $X_6$ with $P_6(s)^2$
at $s=1/j_{11}$ by \cite[Lemma~6.3 and proof of Theorem~1.26]{Beukers}.
In detail, the polynomial $T_p(X,T)$ for either weight has reduction
$X^p(A+BX)$ modulo $p^3$, with $B\equiv1\pmod p$, and $A+BP\equiv0$
for the indicated truncation $P$. At the unit root $v$ the partial
derivatives are
\[
 (T_p)_X\equiv v^pB,\qquad
 (T_p)_T\equiv v^p(A'+B'v)\equiv-v^pBP'\pmod{p^3}.
\]
The first is a unit, justifying implicit differentiation. The power
four in the second modular polynomial comes from the weight of $E_4$.

Choose $w^2=-11$ so that $u(\alpha)=(5+8w)/729$. At this point set
\[
 r=\frac{d\log t}{d\log s}=\frac{2(1+w)}{21},
 \qquad b=\frac12\frac{d\log a}{d\log s}=-\frac1{14}+\frac{2w}{77}.
\]
Logarithmic differentiation of the quotient now gives
\[
 \frac{K^*}{S^*}\equiv r\frac KS+b(1-p/\rho^2)
 \equiv \left(b-\frac{3r}{11}\right)(1-p/\rho^2)\pmod{p^3}.
\]
The second equality uses Qi's $11K+3S\equiv3p$ \cite[Theorem~1.3]{Qi}
and $S\equiv\rho^2$. The constants are integral since $7$ is inert.
Finally $b-3r/11=-15/154$ and $\chi S^*\equiv\rho^2$, proving the claim.
\end{proof}

\begin{lemma}\label{lem:aimsinert}
At inert primes $p>7$,
\[
 \chi M^*\equiv\frac{16}{147} M+\frac{123}{3773}p\pmod{p^2}.
\]
\end{lemma}
\begin{proof}
For this proof take $t=t_3$, $s=t_6$ and $a,u$ from Proposition~\ref{prop:grossdata}. Put $s_0=1/j_{11}$, $v=s/s_0-1$.
Write $\mathcal O$ for the unramified quadratic integer ring over
$\mathbb Z_p$ and choose $w,\xi\in\mathcal O$ with $w^2=-11$,
$\xi^2=-2$. Over $v=0$ choose the two inverse branches $u_\pm(v)$
with $u_\pm(0)=(5\pm8w)/729$. Their derivatives are integral by the
unit check in Proposition~\ref{prop:grossdata}. Define
$A_\pm(v)^2=a(u_\pm(v))$, choosing the values
$(1-w)/\xi$ and $\chi(1+w)/\xi$ at zero, respectively. Frobenius
interchanges the two branches coefficientwise. Set
\[
\begin{aligned}
 B(v)&=A_+(v)/A_-(0),& P(v)&=P_6(s_0(1+v)),\\
 Q(v)&=P_3(t(u_+(v))),& Y(v)&=B(v)Q(v).
\end{aligned}
\]

We need the first correction to $v\mapsto v^p$ only as a Laurent
series. With $Q_{\rm cusp}=\exp(2\pi i\tau)$ write $\sigma$ for
substitution $Q_{\rm cusp}\mapsto Q_{\rm cusp}^p$.
Kronecker's modular polynomial congruence
\cite[equations (35)--(37)]{KZ} gives
\[
 \Phi_p(X,Y)=(X^p-Y)(X-Y^p)+p\,W_p(X,Y),\qquad W_p\in\mathbb Z[X,Y].
\]
Set $X=j$, $Y=j^\sigma$. Dividing by $p$ and reducing yields
$(j^\sigma-j^p)/p=W_p(j,j^p)/(j-j^{p^2})$ modulo $p$.
The denominator has simple roots. Since $v=j_{11}/j-1$, the reduction
$D_0(v)=(v^\sigma-v^p)/p\bmod p$ is a rational function over
$\mathbb F_p$ with expansion
\[
 D_0(v)=d_{-1}/v+d_0+O(v),\qquad d_{-1},d_0\in\mathbb F_p .
\]
Indeed it is the sum of the regular term
$(v(j^p)-v(j)^p)/p$ and the preceding rational function times $v'(j^p)$.
The coefficient field will be essential below.

Write $A=\sqrt{a(u)}$ with constant term one at the cusp. Dividing
the formal period quotients of \cite[Corollary~6.2 and Theorem~1.26]{Beukers}
using $F_6(s)=AF_3(t)$ gives
$P_6(s)A^\sigma\equiv A P_3(t)\pmod{p^2}$.
To transfer this congruence away from the cusp, first work generically.
Modulo $p^2$, $u^\sigma=u^p+pL$ where
\[
 L\equiv
 \frac{(v(u)^p-v(u^p))/p+D_0(v(u))}{v'(u^p)}
 \pmod p .
\]
Here $v'$ differentiates with respect to $u$. This follows by expanding
$v(u^\sigma)=v^\sigma$ once. Solving $(A^\sigma)^2=a(u^\sigma)$ with
residue $A^p$ similarly uses a single division by the unit $2A^p$
in the residual function field. These are rational expressions on
$A^2=a(u)$ localized at $(p)$. Their reduction embeds in the Laurent
series field at the cusp since $u=Q_{\rm cusp}+O(Q_{\rm cusp}^2)$
and $a$ has a simple zero and a simple pole. Thus congruence at the
cusp gives congruence in that localization, by reduction first modulo
$p$ and then after dividing the difference by $p$.

Now substitute the plus branch in $(\mathcal O/p^2)((v))$.
Every denominator with nonzero Laurent reduction is invertible in
this ring by lifting its inverse across the square-zero ideal $(p)$.
The uniqueness of the two first-order lifts and conjugacy of the
branches imply
\[
 A^\sigma\equiv A_-(v^p)+pD_0(v)A_-'(v^p)\pmod{p^2}.
\]
This expansion uses the first-order Taylor formula at $v^p$.
Only finitely many negative powers occur, because $D_0$ has at most
a simple pole. Put $b_\pm=A_\pm'(0)/A_\pm(0)$. In degrees zero through
two we obtain
\[
 P\equiv Y-p b_-D_0Y\pmod{p^2},
 \qquad P\equiv Y\pmod p\ \text{in all degrees below }p.
\]
Indeed the terms suppressed from the two series at $v^p$ have order
at least $p-1$ even after the pole.

Use subscripts for coefficients. By Proposition~\ref{prop:grossdata},
$P_0,Q_0$ vanish modulo $p^2$ and $P_1,Q_1$ modulo $p$.
Put $L_2=P_2\bmod p$.  Then $Y_3\equiv gL_2\pmod p$ with
$g=-1+z_{11}/(2(1-z_{11}))=-1105/1078$. Indeed the sextic
differential equation with $\theta=(1+v)d/dv$ holds for $P$ modulo
$p$ by its coefficient recurrence and divisibility of the final
coefficient. At zero its third and second derivative coefficients
are $1-z_{11}$ and $3(1-z_{11})-3z_{11}/2$, respectively. The first
two nonconstant coefficients in the comparison for discriminant $-11$ give
\begin{align*}
 X&=(P_1-B_0Q_1)/p\equiv-b_-d_{-1} L_2\pmod p,\\
 (P_2-B_0Q_2)/p-B'_0Q_1/p&\equiv gX-b_-d_0L_2\pmod p ,
\end{align*}
where $B_0=B(0)$ and $B'_0=B'(0)$.

Let $\beta=(1-w)/(1+w)$.  Then $B_0=\chi\beta$, $B'_0=B_0 b_+$,
and the logarithmic derivatives of $t,a$ give
\[
 r=\frac{2(1+w)}{21},\quad
 u_2=-\frac{60}{343}-\frac{268w}{3773},\quad
 b_\pm=-\frac1{14}\pm\frac{2w}{77}.
\]
Explicitly, with $\partial=(s/(ds/du))d/du$ these values are
$r=\partial t/t$, $u_2=\partial r-r$, $b_+=\partial a/(2a)$ at
$u_+(0)$. Thus
\[
 P_1=K^*,\quad 2P_2=M^*-K^*,\qquad
 Q_1=rK,\quad 2Q_2=r^2M+u_2K .
\]
As $\beta r^2=16/147$, the quantity
$\Omega=(\chi M^*-(16/147)M)/p$ is rational and integral at $p$.
Put $k_3=3/11$, $k_6=15/154$. The norm of $b_-$ is $27/2156$, a unit.
Multiplying the second coefficient equation by $\chi/b_-$ and
subtracting the term in $X$ gives the following element of $\mathbb F_p$:
\begin{align*}
 -\chi d_0L_2
 &=\frac{(\Omega-k_6-\beta u_2k_3)/2-\beta b_+rk_3-g(k_6-\beta rk_3)}{b_-}\\
 &=-\frac{77}{27}\Omega-\frac{257}{693}
        +\frac{4(3773\Omega-123)}{14553}w.
\end{align*}
The last equality follows by multiplying through by the conjugate
of $b_-$ and using $w^2=-11$. Since $w\notin\mathbb F_p$ and
$14553=3^3\cdot7^2\cdot11$, the coefficient of $w$ vanishes. This
gives the asserted second digit.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:aims}]
Put $k_3=3/11$ and $k_6=15/154$. We first calculate the reciprocal weights. In either kernel let
$z=N_d/b$, $\sigma=(d-1)/d^2$ as before. A minus superscript omits
the final term. For $p>7$ the endpoint relations are
\[
 C\equiv C^- - p^2\pmod{p^3},\qquad D\equiv D^- - p\pmod{p^2}.
\]
The same formulas hold with stars. Telescoping $k h_k$ and
$4k^2h_k/(2k-1)$ gives
\begin{align*}
 -2\sigma D&\equiv (4/z-4)K+2S-(4\sigma+2)C+2\sigma p\pmod{p^2},\\
 T&\equiv 2\sigma z C^-+2(z-1)K-S\pmod{p^3}.
\end{align*}
Indeed the first shifted multiplier divided by $z$ is
$k-1/2+(\sigma+1/2)/(k+1)-\sigma/(2(k+1)^2)$, with endpoint $p h_p$.
The second shift leaves $2\sigma z C+2(z-1)K-S-T$ equal to
$4p^2 h_p/(2p-1)$. In both cases use $h_p\equiv z\sigma/2\pmod p$.

At split primes let $Z=-11Y+2p+p^2/(11Y)$.
Proposition~\ref{prop:grossordinary} gives $S\equiv\chi S^*\equiv Z$
modulo $p^3$ by expanding $x^2=4p-11Y$.  Qi's theorem and
Lemma~\ref{lem:aimssplit} give $K\equiv k_3(p-Z)$ and
$\chi K^*\equiv k_6(p-Z)$ at the same precision.
In \eqref{eq:product} write $A=(z-1)/(z\sigma)$,
$k_d=k_3,k_6$ and $\epsilon=1,\chi$ respectively. Dividing by the
unit $Z$ gives
\[
 \epsilon C^-\equiv (1+A k_d^2)(Z+p^2/Z)-2A k_d^2 p
 \equiv -11(1+A k_d^2)Y+2p \pmod{p^3},
\]
using $1/Z\equiv-1/(11Y)\pmod p$. The two factors $1+A k_d^2$ are
$25/22,26/11$. Subtracting $\epsilon p^2$ gives the first row.
For the next two rows insert these same values into
\begin{align*}
 \epsilon D&\equiv(2+1/\sigma)\epsilon C^-
              +2A k_d(p-Z)-Z/\sigma-\epsilon p\pmod{p^2},\\
 \epsilon T&\equiv 2\sigma z\epsilon C^-+2(z-1)k_d(p-Z)-Z\pmod{p^3}.
\end{align*}
Here $2+1/\sigma=13/2,46/5$ and $2\sigma z=3/4,-15/1024$,
which give the displayed entries by collecting $Y,p,p^2/Y$.

At inert primes $p>7$, the same two shifts with
$S,S^*\equiv0\pmod{p^2}$ give
\begin{align*}
 D&\equiv13C/2,&T&\equiv3C/4+3p/8,\\
 \chi D^*&\equiv(46/5)\chi C^*+(28-\chi)p,&
 \chi T^*&\equiv-(15/1024)\chi C^*-105p/512
 \pmod{p^2}.
\end{align*}
The product in \eqref{eq:product} gives $SC\equiv(25/22)p^2\pmod{p^3}$.
The second moment shift used in Proposition~\ref{prop:grossdata},
now retained modulo $p^2$, gives
\[
 C\equiv(11/3)M+(9/2)K,\qquad
 C^*\equiv(4312/15)M^*+(36/5)K^*\pmod{p^2}.
\]
The leading terms in $\chi C^*-(128/15)C$ cancel by
Lemma~\ref{lem:aimsinert}. The coefficient of $p$ is
\[
 (4312/15)(123/3773)+(36/5)k_6-(128/15)(9/2)k_3=-2/5 .
\]
Substitution gives all three mixed assertions.

The small primes require no transformation. Direct substitution into
the six sums, cancelling factors before reduction, gives the rows
below, using the split precisions at $3,5$ and modulus $49$ at $7$.
\[
\begin{array}{c|ccc|ccc}
p&C&D&T&\chi C^*&\chi D^*&\chi T^*\\ \hline
3&25&1&2&25&1&2\\
5&35&8&92&9&8&121\\
7&33&43&9&24&22&23
\end{array}
\]
Here $Y=1$ at both split primes. At seven,
$S\equiv245\pmod{343}$ and $245\cdot33\equiv25\cdot49/22\pmod{343}$.

It remains to identify the coefficients of $R$. This step also
accounts for the extra factor in the split class $3$.
Put $F_i=n_i!$, and set $b_{ij}=1$ if $n_i-n_j=n_{i-j}$ and
$b_{ij}=1-((i-j)r_0\bmod 11)/11$ otherwise. The two possibilities
for the difference of floors give $(n_i-n_j)!\equiv b_{ij}F_{i-j}$
modulo $p$. Opening the three binomial coefficients and using Wilson
on $F_6,F_2$ with complements $F_5,F_9$ yields
\[
 R\equiv d_{r_0}^2/U_{11,p}^2,\qquad
 d_{r_0}=\frac{b_{42}}{b_{31} b_{63}}\quad(\bmod p).
\]
Indeed the ratio before squaring is
$F_6 F_2(n_4-n_2)!/[F_1 F_4(n_3-n_1)!(n_6-n_3)!]$.
For $r_0=1,\ldots,10$ in order the factors $d_{r_0}$ are
\[
 1,\quad11/5,\quad5/2,\quad1,\quad1,\quad11/4,\quad11,\quad
 11/6,\quad1,\quad11/3 .
\]
At inert primes the assertion follows from
$CU_{11,p}^2=-22$ in Proposition~\ref{prop:grossdata}, with $p=7$
checked directly.

For $p>11$ split, repeat only the character calculation of
Lemma~\ref{lem:grosscartier}. Now multiplication by $p$ fixes the
two cosets, and hence
$\Phi\Omega_+=p^{m+1}L\Omega_+$ with $L^2\equiv U_{11,p}^2$.
The same tensor comparison on the two lines gives
$\Phi\eta=pV\eta$, $\Phi\nu=V^{-1}\nu$ with $V^2=L^2$.
Pairing $\Phi\nu$ with $\eta$ now gives
$\mathcal C\eta=V^{-1}\eta$. Thus $A_0=[x^{p-1}]f_{11}(x)^h$
has $A_0^2=U_{11,p}^{-2}$ modulo $p$. In the change
$f(k^2x)=k^6 f_{11}(x)$ of Proposition~\ref{prop:grossdata} the
coefficient of degree $p-1$ scales by $k^{p-1}$, so
\[
 S^*\equiv k^{2(p-1)} A_0^2=(22/p)A_0^2=\chi A_0^2\pmod p .
\]
Comparison with Proposition~\ref{prop:grossordinary} proves
$U_{11,p}^{-2}\equiv x^2\pmod p$.
The already proved split formula gives $C\equiv25x^2/22\pmod p$,
which proves the asserted table. For $p=3,5$ the defining binomial
squares are respectively $1,4$ modulo $p$, so the small-prime
values above also agree.
\end{proof}

\section{Three polynomial moment applications}\label{more}
We return to the notation of Section~\ref{sec:identity}. In particular
$C$ includes the last term. Put $J=\theta M=\sum_{k=0}^{p-1}k^3 h_k$
before specialization. We use the numbering of version 2 of
\cite{Sun21}. The prime-power precisions are part of the statements.
No priority claim for these consequences is intended.

\subsection{Discriminant nineteen}
\begin{corollary}[Conjecture 2.27]\label{nineteen}
For $p\ne2,3,19$ take $d=6$, $b=-96^3$, $\epsilon=(-6/p)$ and
write $\widehat H=\epsilon H$ for each moment. At split primes put
$X=x^2$ where $4p=x^2+19y^2$. Modulo $p^3$ one has
\[
\begin{aligned}
342^2\widehat M&\equiv305X-3730p/3+70p^2/(3X),\\
342^3\widehat J&\equiv-6235X/3+3445p/3+1750p^2/X .
\end{aligned}
\]
At inert primes the corresponding formulas modulo $p^2$ are
\[
 342^2\widehat M\equiv95\widehat C/6-25p/3,\qquad
 342^3\widehat J\equiv-95\widehat C/6-10900p/3 .
\]
\end{corollary}
\begin{proof}
Put $z=-1/512$, $\sigma=5/36$, $a=25/342$. For $p>5$, the
endpoint calculation following \eqref{tel} gives
$2p^2h_p\equiv z\sigma p^2$ and $C^-\equiv C+p^2$ modulo $p^3$.
Hence \eqref{tel} and \eqref{third} give, modulo $p^3$,
\[
\begin{aligned}
 \widehat M&\equiv\frac1{513}
  (\sigma\widehat C^-/2-\widehat K/2-\sigma\widehat S),\\
 \widehat J&\equiv-\frac1{513}
  (3\widehat M/2+(\sigma+1/2)\widehat K+\sigma\widehat S/2).
\end{aligned}
\]
The divisor $513=27\cdot19$ is a unit.

For split primes we use the public comparison \cite[Theorem D]{PM19}
at $q=19$. We specify exactly the inputs. In its notation $c=\sigma$,
$H=(1-z)a$ and the signed weight $V$ has denominator $2k-1$.
It gives, modulo $p^3$,
\[
 V\equiv2\sigma z\widehat C^--2(1-z)a(p-\widehat S)-\widehat S .
\]
The second shift in the proof of Proposition~\ref{prop:aims} applies
unchanged, since it is an identity of the same sextic kernel with
variable base. It gives $V\equiv2\sigma z\widehat C^-+
2(z-1)\widehat K-\widehat S$. Subtraction gives
$\widehat K\equiv a(p-\widehat S)$. Now
$\widehat S\equiv X-2p-p^2/X$ by Corollary~\ref{E}.
Proposition~\ref{prod} gives
\[
 \widehat C^-\equiv (1+Aa^2)(\widehat S+p^2/\widehat S)-2Aa^2p
 \equiv(394/19)(X-4p)+2p,\qquad A=(1-1/z)/\sigma .
\]
In the order $X,p,p^2/X$, the rows for
$\widehat S,\widehat K,\widehat C^-$ are
\[
 (1,-2,-1),\quad a(-1,3,1),\quad (394/19,2-1576/19,0).
\]
The two linear combinations above now give the split formulas.

For inert $p>19$, Proposition~\ref{prop:grossdata} gives
$\widehat S\equiv0$, $\widehat K\equiv ap$ modulo $p^2$.
Since $\widehat C^-\equiv\widehat C$ to that precision,
$342^2/(2\cdot513)=114$ gives the first inert equality.
In the second one the coefficient of $342^2\widehat M$ is
$-3\cdot342/(2\cdot513)=-1$ and the extra term is
$-(342^3/513)(\sigma+1/2)ap=-10925p/3$.
Finally the values of $(\widehat C,\widehat M,\widehat J)$ by direct
substitution are $(91,45,35)$ modulo $125$ at $5$ and $(43,115,7)$
modulo $169$ at $13$. The former uses $X=1$. These are precisely the
small primes left over.
\end{proof}

\subsection{The point of argument one}
The central-cube assertion below is already the split case of
\cite[Theorem~6.3]{SunK}. We include a short deduction to explain
the common calculation. For the sextic moments compare
\cite[Theorems~4.5, 6.6, 7.6]{SunK}, which treat precision $p^2$.
We use the original version of the conjecture \cite[Conjecture~2.7]{Sun21}.
All three sums there have base $12^3$.

\begin{proposition}[Conjectures 2.4 and 2.7]\label{one}
Let $p>3$ be prime. If $p\equiv1\bmod4$ write $p=x^2+4y^2$,
$X=x^2$, $P=p^2/X$. Then
\[
 M_2(64)\equiv X/6-p/12-P/24\pmod{p^3}.
\]
For $d=6$ and $b=12^3$ put $\epsilon=(p/3)$, $\widehat H=\epsilon H$.
For the same split primes the following hold modulo $p^3$:
\[
 \begin{aligned}
 \widehat K&\equiv-5X/9+5p/18+5P/72,\\
 \widehat M&\equiv25X/486-25p/972-35P/1944,\\
 \widehat J&\equiv5X/2187-5p/4374+187P/69984 .
 \end{aligned}
\]
If $p\equiv3\bmod4$, put
$R_1=(2p+2-2^{p-1})\binom{(p-1)/2}{\lfloor p/4\rfloor}^2$. Then
\[
 (\widehat K,\widehat M,\widehat J)
 \equiv R_1(1/12,-23/648,197/29160)\pmod{p^2}.
\]
\end{proposition}

\begin{proof}
\emph{Two recursions.}
The two bases give $z=1$. For $p>5$ specialize \eqref{third}
both directly and after applying $\theta$. The term $(z-1)\theta M$
leaves $J$ on differentiation at one. The terms from differentiating
the other explicit $z$ factors sum to $p^3h_p$ there. This gives
\[
 M\equiv-\tfrac23((\sigma+1/2)K+\sigma S/2),\qquad
 J\equiv-\tfrac25((\sigma+1/2)M+\sigma K/2)\pmod{p^3}.
\]
At a split prime use the trivial sign in degree two and the stated sign
in degree six. In both cases $\widehat S\equiv4X-2p-P/4$ modulo $p^3$.
These are \cite[Theorem~1.18]{Beukers} with the even coordinate $2y$
and \cite[Theorem~1.13]{SY}, since $(-3/p)=(p/3)$. In the first
evaluation expand the square of the unit root as at the end of
Proposition~\ref{prop:grossordinary}, with trace $2x$.
Since $A=0$ in \eqref{eq:product}, we have
\[
 \widehat C^-\equiv\widehat S+p^2/\widehat S,\qquad
 \widehat K\equiv\sigma(\widehat C^--2\widehat S)
 \equiv\sigma(-4X+2p+P/2)\pmod{p^3}.
\]
Here \eqref{tel} was used with $2p^2h_p\equiv\sigma p^2$.
Inserting $\sigma=1/4$ and $5/36$ in the two recursions yields the
stated split values. For $p=5$, $X=1$, summing $k=0,\ldots,4$ gives
$M_2(64)=56$ and $(\widehat S,\widehat K,\widehat M,\widehat J)
=(19,105,25,90)$ modulo $125$.

\emph{Interpolation at two odd degrees.}
Assume $p\equiv3\bmod4$, $p>3$. In the sextic sum replace $1/6,5/6$
by $u,1-u$ in the rising factorials. The value and its first moment
are polynomials in $u$ over $\Zp$ because $k<p$.
Let $n$ be the integer in $[0,p-1]$ congruent to $-1/6$ modulo $p$.
It equals $(p-1)/6$ or $(5p-1)/6$ according as $p$ is $7$ or $11$
modulo $12$. Both $n$ and $m=p-1-n$ are odd.
At $u=-n$ and $u=1+m$ the period polynomial in $z$ is respectively
$P_n(\sqrt{1-z})^2$ and $P_m(\sqrt{1-z})^2$, where in this paragraph
$P_j$ denotes the Legendre polynomial. To verify this, use
\[
 ((1-t^2)P_j')'+j(j+1)P_j=0,\qquad P_j(1)=1.
\]
For $Y=P_j(\sqrt{1-z})$, the equation becomes
$(1-z)\theta^2Y=z(\theta Y/2-j(j+1)Y/4)$.
Squaring as in Proposition~\ref{prop:grossdata} gives the
three-factor recurrence with $u=-j$ and constant term one. It stops
at $j<p$. The value at one is zero for odd $j$, and the first moment
there is $-E_j^2$, where, by the coefficient of $t$ in Rodrigues' formula,
\[
 E_{2l+1}=P_{2l+1}'(0)=(-1)^l(2l+1)\binom{2l}l/4^l .
\]
For any polynomial $f$ over $\Zp$ the expansion
$f(-n+tp)\equiv(1-t)f(-n)+tf(-n+p)\bmod p^2$ holds for $t\in\Zp$.
Taking $t=(1/6+n)/p$ proves $S\equiv0\bmod p^2$ and
\[
 K\equiv-(1-t)E_n^2-t E_m^2\pmod{p^2}. \tag{*}
\]

\emph{A finite factorial calculation.}
Work modulo $p^2$. For $x\in\Zp$ set
$G(x)=(-1)^N\prod_{1\le i<N,\ p\nmid i}i$ where $N$ represents $x$
modulo $p^2$ in $[1,p^2]$. This definition extends periodically:
the product of all units modulo $p^2$ is $-1$ by pairing inverses.
Thus $G(0)=1$ and $G(x+1)/G(x)$ equals $-x$ at units and $-1$
otherwise. The recurrence gives $G(x)^2G(1-x)^2=1$ by translation
from zero. More precisely $G(x)G(1-x)=(-1)^r$ for the representative
$r$ of $x$ in $[1,p]$ modulo $p$, since the sign changes exactly at
unit steps. In particular $G(1/2)^2=1$ here.

The quotient $G(x+p)/G(x)$ is constant modulo $p^2$ on each residue
class modulo $p$. Indeed its product has one factor for each nonzero
residue, with an overall minus sign. Translating by $p$ multiplies
it by $1+p\sum_{j=1}^{p-1}1/j\equiv1$. By Wilson it has the form
$1+p\,g(x)$, where $g$ takes values modulo $p$ and depends only on
$x\bmod p$. Iterating gives $G(x+pt)=G(x)(1+ptg(x))$ for $t\in\Zp$.
Consequently products and unit quotients of these functions with
affine arguments obey the same first-order interpolation as polynomials.

Put
\[
 F(v)=\frac{4G(1+v/2)^2}{G(1/2)^2 G((1+v)/2)^2}.
\]
The recurrence gives $F(j)=E_j^2$ for odd $1\le j<p$ by expanding
$(1/2)_{(j+1)/2}$. Squared reflection gives $F(-1-v)=F(v)$.
Thus $F(n-p)=F(m)$, and interpolation in (*) gives
\[
 K\equiv-F(-1/6)=-\frac{4}{G(1/12)^2G(5/12)^2}.
\]
To simplify, write
$D(x)=\prod_{i=0}^2G((x+i)/3)/(G(x)G(1/3)G(2/3))$.
Starting with $D(0)=1$, the ratio $D(x+1)/D(x)$ is $1/3$ at units
and $1$ otherwise. For $x=1/4$ take $N=(1+3p^2)/4$. The number of unit
steps is $N-1-\lfloor(N-1)/p\rfloor=(3p^2-3p-2)/4=:b$.
Squaring and reflecting gives
\[
 G(1/12)^2G(5/12)^2=3^{-2b}G(1/4)^4,\qquad
 3^{2b}=3^{3p(p-1)/2-1}\equiv(3/p)/3 .
\]
The last step raises Euler's criterion to the $p$th power. As
$\epsilon=-(3/p)$ this yields $\widehat K\equiv4/(3G(1/4)^4)$.

Finally let $h=(p-1)/2$, $l=(p-3)/4$, $q_2=(2^{p-1}-1)/p$ and
$H_r=\sum_{i=1}^r1/i$. The recurrence for $G$ gives
$g(x+1)-g(x)=1/x$ modulo $p$ at units. Therefore
\[
 g(1/2)-g(1/4)=H_h-H_{(3p-1)/4}=H_h-H_l=q_2\pmod p .
\]
Indeed reflection in $p$ gives the middle equality, and
$H_l-H_h=\sum_{i=1}^h(-1)^i/i$. Pairing $i$ and $p-i$
and using $\binom pi\equiv(-1)^{i-1}p/i\bmod p^2$ in $2^p-2$
gives the last equality. Opening the factorials yields
\[
 \binom hl^2
 =\frac{G(1/2+p/2)^2}{G(1/4+p/4)^2G(5/4+p/4)^2}
 \equiv\frac{16(1+pq_2)}{(1+p)^2G(1/4)^4}.
\]
Since $2p+2-2^{p-1}=1+2p-pq_2$, this gives
$R_1\equiv16/G(1/4)^4$ and $\widehat K\equiv R_1/12$.
The two initial recursions with $S\equiv0\bmod p^2$ now give
the remaining components. This proves the proposition.
\end{proof}

\subsection{A coefficient in the earlier preprint}
We record a difference between the statement and the proof of
\cite[Theorem~7.6, p.~31]{SunK} in version 2. At $p=7$ the first inert
row there has $\lfloor p/12\rfloor=0$ and Fermat quotients $9,104$
at $2,3$. Its proposed value for the untwisted cubic moment is
\[
 -\frac{17}{6912}\bigl(1+7(2/5-3\cdot9-5\cdot104/2)\bigr)
 =9469/1920\equiv34\pmod{49}.
\]
The defining terms for $k=0,\ldots,6$ give instead
\[
 J\equiv 0+13+7+21+0+0+0 \equiv41\pmod{49}.
\]
The proof on that page uses the correct relation
$J\equiv(197/2430)K+(23/1944)S\bmod p^3$, also obtained by
eliminating $M$ in the two recursions above. Here $K\equiv13$,
$S\equiv0\bmod49$, giving $41$ again. The check concerns that
preprint display. It leaves the original conjectural coefficient
$197/29160$ intact.

\section{Scope and reproducibility}
At $p=13$ the two sums of 4.22 are $676$ and $0$ modulo $2197$.
The formula for the cubic sum remains meaningful. The sextic comparison
involves division by $13$, so these residues alone cannot decide a
normalized comparison at that prime. In particular Theorem~\ref{D},
reduced modulo $p^2$, gives Conjecture~28(i) of Z.-W. Sun
\cite[pp.~24--25]{ZW19} for $p\ne 11,13$. At the inert prime $13$,
$676=4\cdot13^2$ supplies the missing case. The original two branches
do not include $11$. The dilation of the linearly weighted sum at
arbitrary length in 28(ii) is a separate question.
The same qualification concerning division applies
at $71$ in 4.18. No extension through those divisions is asserted.

\subsection{Code and reproducibility}

The archive is available at Zenodo.
Reproducibility record: \href{https://doi.org/10.5281/zenodo.25738796}{10.5281/zenodo.25738796}.

The principal scripts in directory \texttt{05\_periods} are \texttt{check.py} and \texttt{moments.cu}. Additional scripts are listed below.
The archive also includes the recorded outputs and SHA-256 manifest.
For the common GPU residue comparison, see \texttt{gpu/vector.cu},
\texttt{gpu/run.py} and \texttt{gpu/verify.py}. The latter independently
reproduces the CUDA result using exact binomial arithmetic. The recorded
table contains 3,088 rows over 193 primes, with 23,539 unpadded residues.
This computation provides finite consistency checks.

The Python program \texttt{check.py} builds exact binomials,
uses Horner evaluation and checks the values using the norm forms and
the factorial products. In \texttt{moments.cu} a separate CUDA kernel
computes consecutive summands using the ratio in Section~\ref{weights}.
The modular products fit in unsigned 64-bit words since
$1500^6<2^{64}$. The list of 239 primes through $1500$
from the CUDA sieve was matched against trial division. The two
implementations agreed entry by entry on the period table. The number
of tests of the asserted evaluations, counting each base separately,
was as follows:
\[
 \begin{array}{c|rrrrr|r}
 &\ref{A}&\ref{B}&\ref{C}&\ref{D}&\ref{E}&\text{total}\\\hline
 \text{split}&115&342&230&234&118&1039\\
 \text{inert}&123&360&242&238&118&1081
 \end{array}
\]
The script \texttt{change.py} checks the differential substitutions
and derivative computations over the rationals and $\mathbb Q(\sqrt6)$.
The script \texttt{grosscheck.py} computes both coefficients of the
elliptic cubic directly by the multinomial theorem and compares the
three moments. The auxiliary calculation in \texttt{weights.py}
checks the reciprocal weights at eleven. For Section~\ref{more},
\texttt{moments19.py} and \texttt{ramified.py} compare the moment
formulas with the defining binomials through $401$ at $76$ and $77$
admissible primes respectively. The latter also tests the interpolation
and factorial identities at the $39$ inert primes. These are finite checks.

\section{Provenance statement}
This draft was developed from earlier research manuscripts with
substantial assistance from OpenAI's ChatGPT and Codex in derivation,
exposition, reference searches, adversarial checks and programming.
The argument in Section~\ref{sec:gross} draws on the earlier joint
preprint \cite{PM19}. Independent human verification of this version,
in particular of the tensor comparison and the boundary specialization
of the modular polynomial, is pending. No formal proof verification
is claimed.

\end{document}